\documentclass[11pt]{article}
\usepackage[letterpaper,textwidth=6.32in,textheight=9.12in,centering,headheight=14pt,headsep=17pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype,booktabs,longtable,array,calc}
\allowdisplaybreaks[2]

\usepackage{fancyhdr}
\usepackage{xcolor}
\usepackage{tikz,needspace,float}
\definecolor{navy}{RGB}{28,57,99}
\usepackage[colorlinks=true,allcolors=navy,bookmarksnumbered=true,hypertexnames=false,
 pdftitle={Daykin's minimum degree conjecture for 3-wise union families},
 pdfauthor={Chengxi Yang},pdfsubject={Extremal set theory}]{hyperref}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}%
  {-2.7ex plus -.6ex minus -.3ex}{1.25ex plus .2ex}{\normalfont\Large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}%
  {-2.1ex plus -.5ex minus -.3ex}{.9ex plus .1ex}{\normalfont\large\bfseries}}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathcal F}
\newcommand{\B}{\mathcal B}
\usetikzlibrary{arrows.meta,calc}
\definecolor{deep}{RGB}{15,94,101}
\definecolor{accent}{RGB}{156,60,26}
\tikzset{axis/.style={draw=black!68,line width=.5pt},
helper/.style={draw=black!46,densely dashed,line width=.45pt}}
\newcommand{\step}[1]{\par\addvspace{.55\baselineskip}\Needspace{3\baselineskip}\noindent\textbf{#1.}\enspace\ignorespaces}
\newtheorem{fact}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem*{definition}{Definition}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Daykin's minimum degree conjecture\\[3pt] for 3-wise union families\par}
\vspace{14pt}
{\large Chengxi Yang\footnote{University of Science and Technology of China.\quad
\href{mailto:ycx991007@mail.ustc.edu.cn}{\texttt{ycx991007@mail.ustc.edu.cn}}}\par}
\vspace{7pt}
{\small 31 December 2026\par}
\end{center}
\begin{abstract}
Suppose no three members of \(\F\subseteq2^{[n]}\) cover \([n]\), even with
repetitions. We prove Daykin's conjecture that some point lies in at most
\(2^{n-4}\) members and characterize all families attaining equality.
We refine a cubic Fourier estimate of Frankl and Wang and verify
the resulting finite system of inequalities by exact rational arithmetic.
\end{abstract}

\section{Introduction}
Write \([n]=\{1,\ldots,n\}\). A family \(\F\subseteq2^{[n]}\) is
\emph{\(r\)-wise union} if no \(r\) members cover \([n]\), even with
repetitions. For \(i\in[n]\), write \(\F(i)\) for the link of \(i\)
and \(d_\F(i)\) for its degree. Thus
\[
 \F(i)=\{F\setminus\{i\}:i\in F\in\F\},\quad
 d_\F(i)=|\F(i)|,\quad \delta(\F)=\min_{i\in[n]}d_\F(i).
\]
How large can the minimum degree \(\delta(\F)\) of an \(r\)-wise union family be?
The Brace--Daykin family~\cite{BD} consists of all sets meeting a fixed
\((r+1)\)-set \(Z\) in at most one point. No \(r\) members cover \(Z\).
The minimum degree is \(2^{n-r-1}\), attained at each point of \(Z\).

\noindent\textbf{Daykin's conjecture} (1978~\cite{D}, see \cite[Conjecture~1.4]{FW}).
If \(r\ge3\), \(n\ge r+1\) and \(\F\) is \(r\)-wise union with
\(\bigcup\F=[n]\), then \(\delta(\F)\le 2^{n-r-1}\).

Daykin and Frankl~\cite{DF} proved this for \(r\ge25\), Frankl~\cite[Theorem~1.7]{F}
for \(r\ge5\), and Frankl and Wang~\cite[Theorem~1.5]{FW} for \(r=4\).
For \(r=3\) they obtained \(\delta(\F)\le(63/736)2^n\)~\cite[Section~4]{FW}.
We give a computer-assisted proof of the sharp bound and characterize equality.

\begin{theorem}\label{thm:main}
Let \(n\ge1\). If \(\F\subseteq2^{[n]}\) is 3-wise union, then
\(\delta(\F)\le 2^{n-4}\). Equality holds if and only if there is
a \(4\)-set \(Z\subseteq[n]\) such that
\[
 \{F\subseteq[n]:|F\cap Z|=1\}\ \subseteq\ \mathcal F\
 \subseteq\ \{F\subseteq[n]:|F\cap Z|\le1\}.
\]
\end{theorem}
In the family on the right, we may delete any sets disjoint from \(Z\).
The degrees on \(Z\) remain unchanged, and even in the family on the left
each outside point has degree \(4\cdot2^{n-5}\).
Frankl and Kupavskii~\cite[Observation~30 and the remark after (26)]{FK}
noted this in terms of complements. We prove that every extremal family
arises by such deletions for some \(Z\).

\subsection{Proof strategy}
In each example two members cover all but two points. Our main task is to
find such a pair whenever \(\delta(\F)\ge2^{n-4}\). Indeed, if the pair misses
just \(i,j\), we adapt the link argument of \cite[Proposition~2.5]{FW}
to obtain \(d_\F(i)d_\F(j)\le2^{2(n-4)}\). Equality must hold.
The two links and the degree condition then determine the other two points of \(Z\)
(Section~\ref{sec:sharp}).

As \(\bigcup\F=[n]\), a pair missing fewer points would extend to a cover by three.
Suppose each pair misses at least three. We may close \(\F\) under subsets.
For \(f=\mathbf1_\F\) of mean \(a\), the 3-wise union condition gives a Fourier identity
expressing \(a^3\) as a signed sum of \(\widehat f(S)^3\) over \(S\ne\varnothing\).
Frankl and Wang~\cite[Section~4]{FW} bound each term by \(M\widehat f(S)^2\),
where \(M=a-2^{1-n}\delta(\F)\). Parseval gives \(a^3\le M(a-a^2)\).
At \(a=1/5\) this yields \(\delta(\F)/2^n\le3/40\), still above \(1/16\).

The common weight \(M\) uses only the minimum degree. By \cite[Fact~3.3]{FW},
however, \(|\widehat f(S)|\le s_i:=a-2^{1-n}d_\F(i)\) for every \(i\in S\).
We can thus use the \emph{largest} degree in \(S\). Ordering the points by
nondecreasing degree, we replace \(M=s_1\) by \(s_{\max S}\). Each drop
\(s_j-s_{j+1}\) affects exactly the terms with \(S\not\subseteq[j]\).
The gain is \((s_j-s_{j+1})R_{[j]}/2\), where \(R_J=2\sum_{S\not\subseteq J}\widehat f(S)^2\)
is the probability that resampling outside \(J\) changes membership of a uniform random set.

Larger gains leave less room for negative terms in the cubic sum.
Section~\ref{sec:setup} bounds \(R_{[j]}\) from below except at \(j=11,12\).
If a pair misses just three points, no member contains all three.
Counting such triples gives the bounds for every \(J\) of either size
(Section~\ref{sec:constraints}). Yet the negative terms force \(R_J\)
below its bound for at least one of the two initial segments (Section~\ref{sec:concentration}).
\begingroup
\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}
\section{Reduction and the two-point case}\label{sec:sharp}
If \(\bigcup\F\ne[n]\), then \(\delta(\F)=0<2^{n-4}\). Assume that \(\F\)
covers \([n]\). This requires \(n\ge4\), since otherwise one member through
each point would suffice. As in \cite[Section~2]{FW}, we ask how few
points a union can miss. Adding subsets of members preserves this minimum.

\begin{definition}
For nonempty \(\F\subseteq2^{[n]}\), the minimum number of points left
\emph{uncovered} by \(j\ge1\) members, with repetitions allowed, is
\[
 t_j(\F)=\min_{(F_1,\ldots,F_j)\in\F^j}
       \left|[n]\setminus\bigcup_{\nu=1}^j F_\nu\right|.
\]
The \emph{downward closure} of \(\F\) is
\[
 \F^\downarrow=\{A\subseteq[n]: A\subseteq F\text{ for some }F\in\F\}.
\]
We call the family a \emph{downset} if \(\F=\F^\downarrow\).
\end{definition}

Write \(t_j=t_j(\F)\). Every tuple in \(\F^\downarrow\) extends member by member
to one in \(\F\) with at least as large a union. Since \(\F\subseteq\F^\downarrow\),
\begin{equation*}
 t_j(\F^\downarrow)=t_j(\F),\qquad
 d_{\F^\downarrow}(i)\ge d_\F(i)\quad(i\in[n]).
\end{equation*}
A pair missing at most one point extends to a cover by three members, so \(t_2\ge2\).
When \(t_2=2\), the two missing points cannot occur together. The trace
bound in \cite[(1.1)]{FW} also limits how often they can occur separately.
\begin{fact}\label{lem:twolinks}
Let \(\F\) be 3-wise union. If \(A_1,A_2\in\F\) and
\(A_1\cup A_2=[n]\setminus\{i,j\}\), where \(i\ne j\), then
\[
                 d_\F(i)d_\F(j)\le 2^{2(n-4)}.
\]
\end{fact}
\begin{proof}
No member contains both \(i,j\), since it would complete a cover.
To use \(A_1\) and \(A_2\) separately, partition
\([n]\setminus\{i,j\}=Y_1\sqcup Y_2\) with \(Y_k\subseteq A_k\),
distributing the overlap arbitrarily. For \(k=1,2\) consider the traces
\[
 \mathcal P_k=\{F\cap Y_k:F\in\F(i)\},\qquad
 \mathcal Q_k=\{F\cap Y_k:F\in\F(j)\}.
\]
No \(P\in\mathcal P_k\) and \(Q\in\mathcal Q_k\) cover \(Y_k\), since
the corresponding members together with \(A_{3-k}\) would cover \([n]\).
In particular, \(P\) and \(Q\) cannot be complements in \(Y_k\).
As in Frankl and Wang~\cite[Observation~2.6 and (2.3)]{FW}, this gives
\[
 \mathcal P_k\cap\{Y_k\setminus Q:Q\in\mathcal Q_k\}=\varnothing,\qquad
 |\mathcal P_k||\mathcal Q_k|\le
 \left(\frac{|\mathcal P_k|+|\mathcal Q_k|}{2}\right)^2
 \le 2^{2|Y_k|-2}.
\]
Since both links lie in \(2^{Y_1\sqcup Y_2}\), the map
\(F\mapsto(F\cap Y_1,F\cap Y_2)\) embeds each link in the product
of its trace families. Multiplying the two bounds gives
\[
 d_\F(i)d_\F(j)
 \le\prod_{k=1}^2|\mathcal P_k||\mathcal Q_k|
 \le 2^{2(|Y_1|+|Y_2|)-4}=2^{2(n-4)}.\qedhere
\]
\end{proof}

To describe equality, write the two families in Theorem~\ref{thm:main} as
\[
 \B_Z^*=\{F\subseteq[n]:|F\cap Z|=1\},\qquad
 \B_Z=\{F\subseteq[n]:|F\cap Z|\le1\}.
\]
\begin{theorem}\label{thm:two}
Let \(\F\subseteq 2^{[n]}\) be 3-wise union with \(t_2=2\). Then
\[
 \delta(\F)\le2^{n-4},\qquad
 \delta(\F)=2^{n-4}\ \Longleftrightarrow\
 \B_Z^*\subseteq\F\subseteq\B_Z\ \text{for some } Z\in\binom{[n]}4.
\]
\end{theorem}
\begin{proof}
Choose \(A_1,A_2\) missing exactly \(i,j\). They still witness \(t_2=2\)
in \(\mathcal H=\F^\downarrow\), so Lemma~\ref{lem:twolinks} gives
\[
 \delta(\F)^2\le\delta(\mathcal H)^2
 \le d_{\mathcal H}(i)d_{\mathcal H}(j)\le 2^{2(n-4)}.
\]

Suppose \(\delta(\F)=2^{n-4}\). In the proof of Lemma~\ref{lem:twolinks}
for \(\mathcal H\), equality holds both within each block and when we
multiply across blocks. Within \(Y_k\), equality in the arithmetic--geometric
mean and complement bounds gives
\begin{equation}\label{eq:traces}
 \begin{aligned}
 |\mathcal P_k|=|\mathcal Q_k|&=2^{|Y_k|-1},\\
 \mathcal Q_k&=\{Y_k\setminus T:T\subseteq Y_k,\ T\notin\mathcal P_k\}.
 \end{aligned}
\end{equation}
Both blocks are nonempty. Omitting even one pair of traces would make the
product bound strict. Thus the links in \(\mathcal H\) are precisely
\[
 \begin{aligned}
 \mathcal H(i)&=\{P_1\cup P_2:P_k\in\mathcal P_k,\ k=1,2\},\\
 \mathcal H(j)&=\{Q_1\cup Q_2:Q_k\in\mathcal Q_k,\ k=1,2\}.
 \end{aligned}
\]
We seek two more points \(x\in Y_1\), \(y\in Y_2\) that, like \(i,j\), cannot
occur together. It suffices to find two members missing just \(x,y\), for
a member containing both would complete a cover. By the product description
we can look for the two missing points one block at a time.
Call \(x\in Y_k\) \emph{essential} if some \(T\in\mathcal P_k\) satisfies
\(T\cup\{x\}\notin\mathcal P_k\).
Every maximal chain has such a step since \(\mathcal P_k\) is a downset of
density \(1/2\). For any essential \(x\), take a witnessing \(T\) and put
\(P_k=T\). By \eqref{eq:traces},
\[
 Q_k:=Y_k\setminus(T\cup\{x\})\in\mathcal Q_k.
 \qquad\text{Thus}\qquad P_k\cup Q_k=Y_k\setminus\{x\}.
\]
For any essential \(x\in Y_1\) and \(y\in Y_2\), joining the traces
in each link now gives two members of \(\mathcal H\) with union
\[
 (\{i\}\cup P_1\cup P_2)\cup(\{j\}\cup Q_1\cup Q_2)
       =[n]\setminus\{x,y\}.
\]
Thus no member of \(\mathcal H\) contains an essential point from each block.

Fix such \(x,y\). If \(\{x\}\in\mathcal P_1\) and \(\{y\}\in\mathcal P_2\),
the product description would give \(\{i,x,y\}\in\mathcal H\).
We may therefore assume \(\{x\}\notin\mathcal P_1\), exchanging blocks if necessary.
By downward closure all sets in \(\mathcal P_1\) avoid \(x\). Exactly half
the subsets of \(Y_1\) avoid \(x\), so \eqref{eq:traces} gives
\[
  \mathcal P_1=\mathcal Q_1=2^{Y_1\setminus\{x\}}.
\]
Every member containing \(x\) therefore avoids \(i,j\).
It also avoids \emph{every} essential point in \(Y_2\).
If there were a second such point \(y'\), these members would all avoid
the same four points \(i,j,y,y'\), giving
\[
 \mathcal H(x)\subseteq 2^{[n]\setminus\{x,i,j,y,y'\}},
 \qquad d_{\mathcal H}(x)\le 2^{n-5}<\delta(\mathcal H).
\]
Thus \(y\) is the only essential point in \(Y_2\). Deleting any other
point preserves membership in \(\mathcal P_2\) by downward closure,
and adding it back does so by the choice of \(y\). Hence
\[
 T\in\mathcal P_2\iff T\cap\{y\}\in\mathcal P_2 .
\]
This makes \(\mathcal P_2\) a \(1\)-junta. Since it is a downset of density
\(1/2\), it contains \(\varnothing\) but excludes \(\{y\}\). Now \eqref{eq:traces} gives
\[
             \mathcal P_2=\mathcal Q_2=2^{Y_2\setminus\{y\}}.
\]

Put \(Z=\{i,j,x,y\}\). We have excluded \(\{i,j\}\) and \(\{x,y\}\),
and the two links exclude the other four pairs in \(Z\).
Thus \(\F\subseteq\mathcal H\subseteq\B_Z\). In the original family, each \(z\in Z\) satisfies
\[
 2^{n-4}\le d_\F(z)\le d_{\B_Z}(z)=2^{n-4}
 \quad\Longrightarrow\quad
 \F(z)=\B_Z(z)=2^{[n]\setminus Z}.
\]
Together these links give \(\B_Z^*\subseteq\F\). Only sets disjoint from \(Z\) may be omitted.

Conversely, if \(\B_Z^*\subseteq\F\subseteq\B_Z\), three members cover
at most three points of \(Z\). Two members of \(\B_Z^*\) containing
all outside points and different points of \(Z\) witness \(t_2=2\). Moreover,
\[
 d_\F(z)=2^{n-4}\ (z\in Z),\qquad
 d_\F(v)\ge 4\cdot 2^{n-5}=2^{n-3}\ (v\notin Z).
\]
Indeed, for \(v\notin Z\) each singleton trace on \(Z\) gives \(2^{n-5}\)
members through \(v\). For \(n=4\) only the first formula is needed.
\end{proof}

\endgroup
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 1pt minus 2pt}
\section{Refining the cubic estimate of Frankl and Wang}\label{sec:setup}
Suppose, towards a contradiction, that \(t_2\ge3\) and \(\delta(\F)\ge2^{n-4}\).
Passing to the downward closure preserves each \(t_j\) and cannot lower any degree
(Section~\ref{sec:sharp}). Write \(\F\) for this downset and \(a=2^{-n}|\F|\) for its density.

The section estimates in Appendix~\ref{app:inputs} require nine coordinates
to remain after fixing six and then three more. If \(n<18\), add \(18-n\)
points, extending each member in all possible ways. This preserves \(a\)
and the normalized degrees \(2^{-n}d_\F(i)\) of the original points.
It preserves the \(t_j\) as well, since every member can include all the
new points. Each new point has normalized degree \(a/2\), at least that
of any original point by downward closure. We may thus assume
\begin{equation}
 \F\text{ is a downset},\quad n\ge18,\quad
 t_2\ge3,\quad t_3\ge1,\quad
 \delta(\F)\ge 2^{n-4}.\label{eq:standing}
\end{equation}
Our estimates will depend on the density \(a\). The supplementary bounds,
combined in Appendix~\ref{app:inputs}, restrict it to a short interval.
\begin{lemma}\label{lem:input-density}
Under \eqref{eq:standing}, \(0.195<a<0.2065\).
\end{lemma}
\subsection{Projection onto a set of coordinates}
How well can a few points of small degree determine membership in \(\F\)?
To measure what we lose by observing only the trace on \(J\subseteq[n]\),
let \(f=\mathbf1_\F\) and take \(V\) uniform on \(2^{[n]}\).
Keep \(V\cap J\) and resample the other coordinates independently and uniformly
to obtain \(V'\). The \emph{resampling error} is \(R_J=\mathbb P(f(V)\ne f(V'))\).
For \(C\subseteq J\) define the \emph{section density}
\[
 \mu_J(C)=\mathbb P(V\in\F\mid V\cap J=C)
 =\frac{|\{F\in\F:F\cap J=C\}|}{2^{n-|J|}} .
\]
Averaging over the coordinates outside \(J\) has a simple Fourier description.
For \(S\subseteq[n]\) put \(\chi_S(V)=(-1)^{|S\cap V|}\) and
\(\widehat f(S)=\mathbb E[f(V)\chi_S(V)]\).
Fourier inversion and Parseval's identity~\cite[Theorem~3.2]{FW} give
\[
 f(V)=\sum_{S\subseteq[n]}\widehat f(S)\chi_S(V),\qquad
 \sum_{S\subseteq[n]}\widehat f(S)^2=\mathbb E[f(V)^2]=a.
\]
Thus \(\widehat f(\varnothing)=a\). The next lemma identifies the sum of
squares lost by averaging. Here \(C\) is uniform on \(2^J\).
\begin{fact}\label{lem:project}
For every \(J\subseteq[n]\),
\begin{equation}\label{eq:resample}
 R_J=2\mathbb E_C[\mu_J(C)(1-\mu_J(C))]
     =2\sum_{S\not\subseteq J}\widehat f(S)^2 .
\end{equation}
\end{fact}

\begin{proof}
Conditional on \(V\cap J=C\), the two indicators are independent with mean
\(\mu_J(C)\). Averaging their probability of disagreement gives the first equality.
A character averages to zero if it uses even one coordinate outside \(J\).
Thus, by \cite[Proposition~8.19]{OD},
\begin{equation}\label{eq:section-expansion}
 \mu_J(C)=\sum_{S\subseteq J}\widehat f(S)\chi_S(C).
\end{equation}
Since \(\mathbb E_C\mu_J(C)=a\), Parseval on \(2^J\) now gives
\(R_J/2=a-\sum_{S\subseteq J}\widehat f(S)^2\), as required.
\end{proof}

A \emph{\(J\)-junta} decides membership from the trace on \(J\) alone.
By \eqref{eq:resample}, \(R_J=0\) exactly when \(\F\) is a \(J\)-junta.
When \(R_J\) is small, a majority vote on each section errs with probability
at most \(R_J\), since \(\min\{u,1-u\}\le2u(1-u)\) for \(0\le u\le1\).
\subsection{The cubic estimate}\label{sec:cubic}
By \eqref{eq:resample}, small error means that most of the sum of squares lies on
subsets of \(J\). To locate this sum, we use a constraint on the cubes. For any \(X,Y\subseteq[n]\),
the sets \(X,Y,[n]\setminus(X\triangle Y)\) cover \([n]\), so they cannot all
belong to \(\F\). Frankl and Wang~\cite[(3.2) and Section~4]{FW} give, for \(k=3\),
\[
 \sum_{|S|\ {\rm even}}\widehat f(S)^3
   =\sum_{|S|\ {\rm odd}}\widehat f(S)^3.
\]
Absorb the parity signs into \(A_S=(-1)^{|S|+1}\widehat f(S)\).
Separating \(A_\varnothing=-a\) gives
\begin{equation}\label{eq:cubic}
 \sum_{\varnothing\ne S\subseteq[n]} A_S^3=a^3 .
\end{equation}
Parseval fixes the sum of squares. To see which indices can account for
the cubes in \eqref{eq:cubic}, we bound the remaining factor by the degrees.
\begin{fact}\label{lem:single}
For \(i\in[n]\) let \(s_i=\widehat f(\{i\})=A_{\{i\}}\). Then
\[
 s_i=a-2^{1-n}d_\F(i),\qquad 0\le s_i\le \bar s:=a-\tfrac18.
\]
For every nonempty \(S\subseteq[n]\), \( |\widehat f(S)|\le\min_{i\in S}s_i\).
\end{fact}
\begin{proof}
Members avoiding and containing \(i\) contribute \(+1\) and \(-1\), respectively,
to \(2^ns_i\), giving the formula. Deleting \(i\) injects the second class into the
first, so \(s_i\ge0\). The upper bound follows from \eqref{eq:standing}.
For a downset, Frankl and Wang~\cite[Fact~3.3]{FW} give
\(|\widehat f(S)|\le s_i\) for every \(i\in S\).
\end{proof}

In \cite[Section~4]{FW}, Frankl and Wang use
\(M=\max_i s_i=a-2^{1-n}\delta(\F)\) to obtain
\[
 a^3\le \sum_{S\ne\varnothing}|\widehat f(S)|^3
      \le M(a-a^2),\qquad
 \frac{\delta(\F)}{2^n}\le\frac{a(1-2a)}{2(1-a)}.
\]
At \(a=1/5\) this gives \(3/40>1/16\). Of the bounds in \cite[Fact~3.3]{FW}
we use the smallest for each \(S\ne\varnothing\). This weight
\(m_S=\min_{i\in S}s_i\) improves on \(M\) whenever some \(i\in S\) has degree above the minimum.
Since \(A_S^3\le m_S A_S^2\),
\begin{equation}\label{eq:local-cubes}
 a^3\le \sum_{S\ne\varnothing}m_S\widehat f(S)^2
 \le \Bigl(\max_i s_i\Bigr)(a-a^2).
\end{equation}

\subsection{From the cubic sum to coordinate projections}\label{sec:prefixes}
To measure the improvement in \eqref{eq:local-cubes}, order the points by
nondecreasing degree, breaking ties arbitrarily. By Lemma~\ref{lem:single},
\(s_0:=\bar s\ge s_1=M\ge\cdots\ge s_n\ge s_{n+1}:=0\).
For \(S\ne\varnothing\), the last point of \(S\) determines both its weight and the saving over \(M\).
\[
 m_S=s_{\max S}=\sum_{j=\max S}^n(s_j-s_{j+1}),\qquad
 M-m_S=\sum_{1\le j<\max S}(s_j-s_{j+1}).
\]
Thus for \(j\ge1\) the drop \(s_j-s_{j+1}\) contributes to the weight \(m_S\)
if \(S\subseteq[j]\), and to the saving \(M-m_S\) if \(S\not\subseteq[j]\).
By \eqref{eq:resample}, for \(0\le j\le n\) with \([0]=\varnothing\),
\[
 \sum_{\varnothing\ne S\subseteq[j]}\widehat f(S)^2
 =a-\frac{R_{[j]}}2-a^2
 =\left(\frac a2-a^2\right)+\frac12(a-R_{[j]}).
\]

Include \(j=0\) so the drops sum to \(\bar s\). Summing first over \(S\) now gives
\begin{equation}\label{eq:by-prefix}
 \sum_{S\ne\varnothing}m_S\widehat f(S)^2
 =\left(\tfrac a2-a^2\right)\bar s+\frac12\sum_{j=0}^n(s_j-s_{j+1})(a-R_{[j]}).
\end{equation}
Adding the two gaps in \eqref{eq:local-cubes} identifies the two sources of loss in the original estimate.
\begin{equation}\label{eq:loss}
 M(a-a^2)-a^3
 =\frac12\sum_{j=1}^{n-1}(s_j-s_{j+1})R_{[j]}
   +\sum_{S\ne\varnothing}(m_S-A_S)A_S^2 .
\end{equation}
By \eqref{eq:resample} the first sum is the saving. The second is the loss in
bounding \(A_S^3\) by \(m_S A_S^2\). Both are nonnegative. Lower bounds on
\(R_{[j]}\) thus limit the contribution of the negative \(A_S\) to the second sum.
\subsection{A comparison line for the initial segments}\label{sec:line}
\enlargethispage{1pt}
To bound \eqref{eq:by-prefix} we seek a function \(\Lambda\) with \(\Lambda(0)=0\)
and \(a-R_{[j]}\le\Lambda(j)\) for all \(j\). Since \(s_j-s_{j+1}\ge0\), we can
use this bound term by term. Summation by parts then gives
\begin{equation}\label{eq:weighted-envelope}
 \sum_{j=0}^n(s_j-s_{j+1})(a-R_{[j]})
 \le\sum_{j=0}^n(s_j-s_{j+1})\Lambda(j)
 =\sum_{i=1}^ns_i\bigl(\Lambda(i)-\Lambda(i-1)\bigr).
\end{equation}
A line of slope \(c\) up to an integer \(k\) and constant thereafter gives just
\(c\sum_{i=1}^ks_i\). Lowering \(\Lambda\) sharpens the Fourier bound in
\eqref{eq:weighted-envelope}, but makes the lower bound \(R_{[j]}\ge a-\Lambda(j)\)
harder to prove by counting traces. For short segments we have the following
estimates (Appendix~\ref{app:inputs}).\footnote{For \(7\le d=|J|\le10\), the
proof uses a nonempty section at the trace \(\{5,6,7\}\) after
shifting the \(d\) coordinates. The same argument does not ensure this for \(d=11,12\).
See B40, Theorem~3, and B80, Section~2 of the supplement.}
\begin{lemma}\label{lem:input-prefix}
Under \eqref{eq:standing}, for every \(J\subseteq[n]\) with \(1\le |J|\le10\),
\[
 a-R_J\le
 \begin{cases}
 0.0153|J|,&1\le |J|\le9,\\
 0.1556,&|J|=10.
 \end{cases}
\]
\end{lemma}
Since \(R_{[j]}\ge0\), we can make the line horizontal from some point \((h,a)\), \(h>10\).
If \(a/h<0.0153\), the line from the origin to \((h,a)\) falls below the bound
of Lemma~\ref{lem:input-prefix} at \(j=9\). We allow a bend at 10, the last length
covered by the lemma. With initial slope \(\sigma\) and \(\beta=(a-10\sigma)/(h-10)\), put
\[
 \Lambda(j)=
 \begin{cases}
 \sigma j,&0\le j\le10,\\
 10\sigma+\beta(j-10),&10\le j\le h,\\
 a,&j\ge h .
 \end{cases}
\]
Table~\ref{tab:parameters} balances these requirements by choosing \(h,\sigma\) for each density interval
\([\ell,b]\). Rows 6--12 use one slope \(\sigma=\beta=a/h\). The last column lists extra
lengths to check besides 11 and 12. All decimals are exact.
\begin{center}
\begin{minipage}{\linewidth}
\centering\small
\refstepcounter{table}\label{tab:parameters}
\textbf{Table \thetable.} Parameters for the comparison line and lengths requiring extra bounds.\par
\smallskip
\begin{tabular}{@{}rcrrc@{}}
\toprule
Row & Closed density interval & \(h\) & \(\sigma\) & Lengths \\
\midrule
1 & \([0.195,0.1958]\) & \(13.36\) & \(0.01530\) & 10, 13 \\
2 & \([0.1958,0.1965]\) & \(13.32\) & \(0.01542\) & 10, 13 \\
3 & \([0.1965,0.197]\) & \(13.39\) & \(0.01556\) & 13 \\
4 & \([0.197,0.198]\) & \(13.30\) & \(0.01556\) & 13 \\
5 & \([0.198,0.200]\) & \(13.00\) & \(0.01556\) & --- \\
\midrule
6 & \([0.200,0.201]\) & \(12.80\) & \(a/h\) & --- \\
7 & \([0.201,0.202]\) & \(12.73\) & \(a/h\) & --- \\
8 & \([0.202,0.203]\) & \(12.67\) & \(a/h\) & --- \\
9 & \([0.203,0.204]\) & \(12.61\) & \(a/h\) & --- \\
10 & \([0.204,0.205]\) & \(12.56\) & \(a/h\) & --- \\
11 & \([0.205,0.206]\) & \(12.50\) & \(a/h\) & --- \\
12 & \([0.206,0.2065]\) & \(12.45\) & \(a/h\) & --- \\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}
At length 10 the bound \(0.1556\) exceeds \(10\sigma\) in rows 1 and 2.
At length 13 the line is still rising in rows 1--4.
For these entries we use the degree order (Appendix~\ref{app:inputs}).
\begin{lemma}\label{lem:extra}
Under \eqref{eq:standing}, in any nondecreasing order of degree,
\[
 \begin{array}{ll}
 a-R_{[10]}\le10\sigma&\text{in rows 1 and 2},\\
 a-R_{[13]}\le10\sigma+3\beta&\text{in rows 1--4}.
 \end{array}
\]
\end{lemma}

As \(\sigma\ge0.0153\) throughout and \(\sigma\ge0.01556\) in rows 3--12,
Lemmas~\ref{lem:input-prefix} and~\ref{lem:extra} give \(a-R_{[j]}\le\Lambda(j)\) for \(1\le j\le10\)
and for \(j=13\) if \(h>13\). At \(j=0\) use \(a-R_\varnothing=2a^2-a<0\),
and for \(j\ge h\) use \(R_{[j]}\ge0\). Since \(12<h<14\), only 11 and 12 remain.

\subsection{The two remaining lengths}
By Lemma~\ref{lem:input-density} we can choose a row containing \(a\). For this row put \(r_d(a)=a-\Lambda(d)\), so
\begin{equation}\label{eq:thresholds}
 r_d(a)=(a-10\sigma)\frac{h-d}{h-10},\qquad d\in\{11,12\}.
\end{equation}
At a shared endpoint either row will do, provided we use the same row in
Lemmas~\ref{lem:exclude} and~\ref{lem:small}. In Section~\ref{sec:constraints} we count missed triples to bound \(R_J\) for every \(d\)-set \(J\).
\begin{lemma}\label{lem:exclude}
Under \eqref{eq:standing},
\[
 R_J\ge r_d(a)\qquad
 \text{for every }d\in\{11,12\}\text{ and every }J\in\binom{[n]}d.
\]
\end{lemma}
Taking \(J=[d]\) completes the comparison of Section~\ref{sec:line},
\begin{equation}\label{eq:prefix-envelope}
 a-R_{[j]}\le\Lambda(j)\qquad(0\le j\le n).
\end{equation}
\Needspace{4\baselineskip}
Yet the negative terms in \eqref{eq:cubic} force a violation of \eqref{eq:prefix-envelope} (Section~\ref{sec:concentration}).
\begin{lemma}\label{lem:small}
Under \eqref{eq:standing}, in any nondecreasing order of degree,
\begin{equation}
 \text{there exists }d\in\{11,12\}\text{ such that }\quad
 R_{[d]}<r_d(a).\label{eq:small-initial-error}
\end{equation}
\end{lemma}

\section{The upper bound from forbidden traces}\label{sec:constraints}
Fix \(J\in\binom{[n]}d\), \(d=11,12\), and a row \([\ell,b]\) of Table~\ref{tab:parameters}
containing \(a\). Lemma~\ref{lem:exclude} requires \(a-R_J\le\Lambda(d)\).
Suppose instead that \(R_J<r_d(a)\). Then
\(\sum_{S\not\subseteq J}\widehat f(S)^2<r_d(a)/2\) by \eqref{eq:resample}.
To contradict this, we count disjoint pairs whose union misses just three
points, all in \(J\). The count has a Fourier expression, and each missed
triple rules out all traces containing it.

\subsection{A triple missed by two members}
Call \(T\in\binom J3\) \emph{missed} if
\(F_1\cup F_2=[n]\setminus T\) for some \(F_1,F_2\in\F\).
No member contains a missed triple. For every \(C\subseteq[n]\) put
\(w_C=\mathbb P(V\in\F\mid C\subseteq V)=\mu_C(C)\).
If \(C\subseteq J\), downward closure gives \(w_C>0\) exactly when \(C\)
occurs as a trace on \(J\), i.e., \(\mu_J(C)>0\). The next bounds
limit how many disjoint pairs can miss a given triple and how many
missed triples can share two points (Appendix~\ref{app:inputs}).
\begin{lemma}\label{lem:input-sections}
Under \eqref{eq:standing}, \(\mu_T(\varnothing)-w_T<12/25\) for every
\(T\in\binom{[n]}3\). If \(P\in\binom{[n]}2\) and \(Y\) is a 4-set
in \([n]\setminus P\), then
\(\sum_{u\in Y}w_{P\cup\{u\}}>1/16000\).
\end{lemma}

If \(F_1,F_2\) miss \(T\), so do the disjoint sets \(F_1,F_2\setminus F_1\), both in \(\F\) by downward closure.
For \(T\in\binom J3\) take \(Y\) uniform on \(2^{[n]\setminus T}\),
put \(\bar Y=([n]\setminus T)\setminus Y\) and write
\begin{equation}
 b_T=\mathbb P(Y,\bar Y\in\mathcal F).\label{eq:witness}
\end{equation}
Thus \(b_T>0\) exactly when \(T\) is missed.
Let \(\mathcal M\) be the 3-uniform hypergraph of missed triples on \(J\).
We compare its edge count \(m=|\mathcal M|\) with \(B=\sum_{T\in\mathcal M}b_T\).

For \(T\in\mathcal M\), we have \(w_T=0\). The events \(Y\in\F\) and
\(\bar Y\in\F\) are respectively decreasing and increasing in \(Y\).
By Harris's inequality~\cite[arXiv v3, p.~3, Lemma~1 and the paragraph following it]{BR}
and Lemma~\ref{lem:input-sections},
\[
 b_T\le\mu_T(\varnothing)^2=(\mu_T(\varnothing)-w_T)^2<(12/25)^2=:D.
\]
Thus \(m\ge B/D\). To express this lower bound in Fourier coefficients,
complement outside \(T\) and write \(b_T\) as a signed sum of squares.
As \(b_T=0\) off \(\mathcal M\), we can sum over all triples in \(J\).
Each \(S\) occurs once per triple in \(S\cap J\) (Appendix~\ref{app:counts}), giving
\begin{equation}
 B=\sum_{T\in\mathcal M} b_T
   =64\sum_{S\subseteq[n]}(-1)^{|S|+1}
           \binom{|S\cap J|}{3}\widehat f(S)^2 .\label{eq:triple-mass}
\end{equation}
\subsection{Traces and layers}\label{counting-independent-sets}
A trace in \(\mathcal P:=\{C\subseteq J:\mu_J(C)>0\}\) must be independent
in \(\mathcal M\). How many traces does this exclude? First, no pair of points lies
in four edges, since then all four terms in the second inequality of
Lemma~\ref{lem:input-sections} would vanish.

Fix \(i\in J\). The link graph of pairs forming an edge with \(i\) has maximum
degree at most three. Given \(i\in V\), the set \(V\cap(J\setminus\{i\})\)
is uniform and must be independent in this graph if \(V\in\F\).
Thus at least \(2^{1-n}d_\F(i)\ge1/8\) of its vertex subsets are independent.
With thirteen or more edges this fraction would be at most \(31/256<1/8\)
(Appendix~\ref{app:counts}). Hence each vertex lies in at most twelve
missed triples, giving \(3m\le12d\).

To count the losses on each layer, put \(N_j=\binom dj\) and distinguish its
density \(P_j=\mathbb P(V\in\F\mid |V\cap J|=j)\) from its contribution to \(a\),
\[
 h_j=\mathbb P(V\in\F,\ |V\cap J|=j)
 =2^{-d}\sum_{C\in\binom Jj}\mu_J(C)=2^{-d}N_jP_j,\qquad \sum_{j=0}^d h_j=a.
\]
Deleting a random point from a uniform \((j+1)\)-set gives a uniform \(j\)-set,
so \(P_j\ge P_{j+1}\) by downward closure. The \(h_j\) need not decrease, since
layer sizes vary. Set \(P_{d+1}=0\) and \(\rho_j=P_j-P_{j+1}\). Then
\[
 \rho_j\ge0,\qquad \sum_{j=0}^d\rho_j=P_0\le1,\qquad
 h_j=2^{-d}N_j\sum_{i=j}^d\rho_i .
\]
The \(m\) edges exclude \(m\) triples and at least \((d-6)m\) distinct 4-sets
(Appendix~\ref{app:counts}). Each remaining trace has density at most one, so
\(2^dh_3\le N_3-m\) and \(2^dh_4\le N_4-(d-6)m\). Substituting \(m\ge B/D\)
links the layer probabilities to the Fourier squares in \eqref{eq:triple-mass},
\begin{equation}
  2^dh_3+B/D\le N_3,\qquad 2^dh_4+(d-6)B/D\le N_4. \label{eq:layers}
\end{equation}
\subsection{Combining the inequalities}\label{sec:exclusion}
There is a second link between these quantities. On layer \(j\),
\(\sum_{i\in J}\chi_{\{i\}}(V)=d-2j\). Averaging against \(f\) and applying
the parity identities of Appendix~\ref{app:counts} to \(Y_1=\sum_{i\in J}s_i\) gives
\begin{equation}\label{eq:layer-bridge}
 \sum_{j=0}^d (d-2j)h_j=Y_1
 =4\sum_{|S|\ \mathrm{odd}}|S\cap J|\,\widehat f(S)^2 .
\end{equation}
As \(m\) increases, \(B\le Dm\) weakens but more traces are forbidden.
For each \(d\) and row \([\ell,b]\), split \(0,\ldots,4d\) into intervals
\([m_-,m_+]\). These three choices specify a \emph{group}. Within a group,
\(B\le Dm_+\), while just \(m_-\) edges suffice to bound the number of
independent sets (Appendix~\ref{app:counts}). Appendix~\ref{app:other} uses
this count to bound the Fourier squares at odd indices disjoint from \(J\).

Each group uses its own combination of \eqref{eq:layers}, \eqref{eq:layer-bridge}, \(R_J\le r_d(a)\)
and the bounds in Appendices~\ref{app:counts} and~\ref{app:other}. Multipliers are nonnegative for upper
bounds, unrestricted for equalities and zero for unused rows. Expanding \(R_J,B\)
in Fourier squares and \(h_j\) in the \(\rho_i\) gives
\[
 \sum_{S\ne\varnothing} c_S\widehat f(S)^2+\sum_{i=0}^d b_i\rho_i\le J_0(a).
\]
The nonnegative weights \(\widehat f(S)^2\) and \(\rho_i\) sum to \(a-a^2\) and \(P_0\),
respectively, both at most one. Hence the left side is at least
\[
 \eta=\min\{0,\min_{S\ne\varnothing}c_S\}+\min\{0,\min_{0\le i\le d}b_i\}.
\]
It remains to show \(J_0(a)<\eta\) throughout \([\ell,b]\), independently of \(n\).
Since \(c_S\) depends only on \(|S\cap J|\), whether \(S\subseteq J\), and the parity of \(|S|\),
there are \(d+2(d+1)=3d+2\) types of Fourier columns and \(d+1\) layer variables.
For fixed multipliers \(J_0(a)\) has degree at most two, since only \(a/2-a^2\)
contributes a quadratic term. Its largest Bernstein coefficient on \([\ell,b]\)
bounds \(J_0\) above throughout the interval. Appendix~\ref{app:dual} verifies the following bounds for all groups.
\begin{fact}\label{lem:rational}
For each \(d\) and each row, the intervals for the number of missed triples partition
\(\{0,\ldots,4d\}\). There are \(69\) groups in all, \(35\) for
\(d=11\) and \(34\) for \(d=12\). In each group there are rational
multipliers, fixed throughout \([\ell,b]\), such that
\[
 \eta-J_0(a)\ge
 \begin{cases}
  14949/10^6,&d=11,\\
  32797/10^6,&d=12 .
 \end{cases}
\]
\end{fact}
The group containing \(m\) gives \(\eta\le J_0(a)<\eta\). This proves Lemma~\ref{lem:exclude} and hence \eqref{eq:prefix-envelope}.
\clearpage
\section{The Fourier estimate and the contradiction}\label{sec:concentration}
\subsection{Negative coefficients and their neighbours}
How large a loss can the negative \(A_S\) cause? Subtracting \eqref{eq:cubic} from \eqref{eq:by-prefix} gives
\begin{equation}\label{eq:budget}
 \tfrac12\sum_{j=0}^n(s_j-s_{j+1})(a-R_{[j]})-\Bigl(a^3-(\tfrac a2-a^2)\bar s\Bigr)
   =\sum_{S\ne\varnothing}(m_S-A_S)A_S^2 .
\end{equation}
All summands on the right are nonnegative. Each \(A_T<0\), \(T\ne\varnothing\), costs at least \(m_T A_T^2\).

For independent uniform \(X,X'\), multiply \(f(X)f(X')f([n]\setminus(X\triangle X'))=0\)
by \(\chi_{\{i\}}(X)\) and average. Orthogonality gives \(\sum_S A_S^2 A_{S\triangle\{i\}}=0\)
(Appendix~\ref{sec:neighbours}). Removing \(S=\varnothing,\{i\}\) and putting \(T=S\triangle\{i\}\) gives
\begin{equation}\label{eq:negative}
 \sum_{T\notin\{\varnothing,\{i\}\}}(-A_T)A_{T\triangle\{i\}}^2
       =a s_i(a-s_i).
\end{equation}
If \(s_i>0\), some \(A_T<0\). Its contribution in \eqref{eq:negative} depends on a neighbour of \(T\).

\subsection{The two slopes}
Suppose \(R_{[d]}\ge r_d(a)\) for both \(d=11,12\), so \eqref{eq:prefix-envelope} holds.
Let \(p_i\) be the length of \([i-1,i]\cap[0,h]\), so \(\sum_i p_i=h\).
Write \(x=\sum_i p_i s_i\) and \(v=\sum_{i>10}p_i s_i\).
The increments of \(\Lambda\) in \eqref{eq:weighted-envelope} are \(\sigma\) up to 10
and \(\beta p_i\) thereafter. Thus
\begin{equation}\label{eq:two-rate}
 \sum_{j=0}^n(s_j-s_{j+1})(a-R_{[j]})\le Y,\qquad
 Y=\begin{cases}
  \sigma(x-v)+\beta v,&\text{rows 1--5},\\
  ax/h,&\text{rows 6--12}.
 \end{cases}
\end{equation}
We use \eqref{eq:prefix-envelope} only via \eqref{eq:two-rate}. Weight \eqref{eq:negative} by \(p_i s_i\), sum over \(i\) and drop nonpositive terms to get
\[
 \textstyle a\sum_i p_i s_i^2(a-s_i)\le
 \sum_{T\ne\varnothing,\,A_T<0}|A_T|\,D_T,\qquad
 D_T=\sum_i p_i s_i A_{T\triangle\{i\}}^2 .
\]
Since \(m_T\ge|A_T|>0\), completing the square gives \(2g|A_T|D_T\le m_T A_T^2+g^2D_T^2/m_T\) for \(g>0\).
Here \eqref{eq:budget} covers \(m_T A_T^2\). In \(D_T^2\) a repeated singleton \(\{j\}\) gives \(s_j^4\).
Appendix~\ref{sec:moment-derivation} adjusts the weights. By Lemmas~\ref{lem:input-pair} and~\ref{lem:weighted-moment}, for \emph{every}
\((B_0,\theta,F)\) admissible for \(a,h,x\) (Appendix~\ref{sec:parameters}),
\[
 B_0-\theta Y+\sum_i p_i F(s_i)\le0,\qquad F(t)=t^2(A-Bt+Ct^2),\qquad\theta>0.
\]
A tangent at \(u\) lying below \(F\) on \([0,\bar s]\) gives, on summing with weights \(p_i\),
\[
 \sum_i p_i F(s_i)\ge hF(u)+(x-hu)F'(u).
\]
In rows 6--12, \(Y=ax/h\), so one tangent leaves only \(x\) for fixed \(a\).
In rows 1--5 we match the two slopes of \(Y\) with separate tangents for \(i\le10\)
and \(i>10\). The weighted sums \(x-v\) and \(v\) give an affine lower bound in \(v\),
so it suffices to check the endpoints of \([0,(h-10)\bar s]\).

For \emph{each} \(a\) in the row and each \(x\in[0,h\bar s]\), Lemma~\ref{lem:tangent} supplies an admissible
triple and tangents giving \(B_0-\theta Y+\sum_i p_i F(s_i)>0\).
This contradicts Lemma~\ref{lem:weighted-moment} and proves the following.
\begin{lemma}\label{lem:moment-bound}
Under \eqref{eq:standing}, in any nondecreasing order of degree and for every row of
Table~\ref{tab:parameters} containing \(a\), the sum in \eqref{eq:two-rate} is strictly greater than \(Y\).
\end{lemma}
\step{Completion of the proof of Theorem~\ref{thm:main}}
By Lemma~\ref{lem:moment-bound}, \eqref{eq:two-rate} fails, so \(R_{[d]}<r_d(a)\)
for some \(d\in\{11,12\}\). This proves Lemma~\ref{lem:small} and contradicts
Lemma~\ref{lem:exclude} at \(J=[d]\). Hence
\(\delta(\F)<2^{n-4}\) for \(t_2\ge3\). Theorem~\ref{thm:two} settles
\(t_2=2\), and a noncovering family has minimum degree zero.\hfill\(\square\)
\clearpage
\section*{Proof files and verification}
Appendices~\ref{app:inputs}--\ref{app:moment} reduce the remaining estimates to finite inequalities.
The source archive includes the supporting proofs, data and programs.
After extracting it, run \texttt{python3 -I anc/prepare.py} from the directory
containing \texttt{main.tex}. This restores the files listed on the next page
and checks their hashes. See \texttt{README.md} and \texttt{REPLAY.md} for the
exact rational checks. These do not constitute a full Lean formalization.
\section*{Use of generative AI}

The author made extensive use of ChatGPT and Codex in developing the
proof, writing and testing the code used to generate and verify the
computational certificates, and drafting and revising the manuscript.
The author takes full responsibility for the content and correctness
of the paper and its supplement.

\clearpage
\appendix
\phantomsection
\pdfbookmark[0]{Technical appendices}{technical-appendices}
\begin{center}
{\Large\bfseries Technical appendices}\\[4pt]
{\small Daykin's minimum degree conjecture for 3-wise union families}
\end{center}
\subsection*{Guide to the supplementary files}
The supplement in \texttt{anc/daykin-proof-supplement-v1/} retains its original
numbering. The table below gives the corresponding references in this article.
Appendix~\ref{app:inputs} gives the auxiliary bounds.
The moment estimates from the original Appendix B now appear in
Appendix~\ref{app:moment}, and the exclusion argument from the original
Appendix C appears in Appendices~\ref{app:counts}--\ref{app:dual}.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Supplement & This article\\
\midrule
(H) & Standing assumptions \eqref{eq:standing}\\
Density (Lemma 5) & Lemma~\ref{lem:input-density}\\
Small sets and extra prefixes & Lemmas~\ref{lem:input-prefix} and \ref{lem:extra}\\
Prefix comparison & \eqref{eq:prefix-envelope}\\
Low-density projection & Lemma~\ref{lem:small}, rows 1--5 of Table~\ref{tab:parameters}\\
Pair coefficient (Lemma 8) & Lemma~\ref{lem:input-pair}\\
Three-point sections (Lemma 9) & Lemma~\ref{lem:input-sections}\\
Weighted moment (M1) & Lemma~\ref{lem:weighted-moment}\\
\bottomrule
\end{tabular}
\end{center}

\begingroup\small
\begin{itemize}
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item \texttt{INPUTS.md} lists the results used in Appendix~\ref{app:inputs}
and points to their proofs. It also corrects the subscript in (3) of
\texttt{Daykin\_B48.md}. The squares of the coefficients of odd order
sum to \(a/2\).
\item \texttt{WeightedMoment.md} contains the proof of Lemma~\ref{lem:weighted-moment}.
\item To check the computations, follow \texttt{REPLAY.md} with Python assertions enabled.
For Table~\ref{tab:parameters}, use \texttt{B80.py} for rows 1--5,
then \texttt{original.py} and \texttt{independent.py} for rows
6--12 and the 69 exclusions in Appendix~\ref{app:dual}.
The last two programs use the same multipliers to reconstruct
the inequalities for each group.
\end{itemize}
\noindent All finite computations use exact rational arithmetic.
The proofs in the article and supplement justify the reduction
to these computations. The checks do not constitute a formal
verification of the full proof in Lean.
\endgroup
\section{Auxiliary bounds on densities and sections}\label{app:inputs}

Labels such as B31 and B36 refer to the proofs listed in
\texttt{INPUTS.md}. We give the order in which the bounds are used and
check the hypotheses needed at each stage.
Throughout this appendix we assume \eqref{eq:standing}. Thus \(\F\)
is a downset on \([n]\) with \(n\ge18\), \(t_2\ge3\), \(t_3\ge1\)
and \(2^{-n}\delta(\F)\ge1/16\). Write \(a=2^{-n}|\F|\) and
\(f=\mathbf1_\F\).

\subsection{Density and Fourier coefficients of order two}
The moment estimate in Appendix~\ref{app:moment} needs an upper bound on
\(-\widehat f(P)\) for pairs \(P\). This quantity is the change in density
under a contraction preserving both conditions on uncovered points.

\step{Contracting a pair}
As in B31, Section~2.1, fix \(P=\{i,j\}\). Since \(\chi_P\) is negative precisely on
sets meeting \(P\) in one point, we use the two sections with
singleton traces on \(P\). Put
\(\mathcal U=\{F\setminus P:F\in\F,\ F\cap P=\{i\}\}\).
Define \(\mathcal V\) similarly with \(j\) in place of \(i\).
Replace \(P\) by a new point. Take \(\mathcal U\cup\mathcal V\)
as the section avoiding the new point and \(\mathcal U\cap\mathcal V\)
as the section containing it. For \(V\) uniform on \(2^{[n]}\),
the density of the contracted family is
\[
a_P=\frac{|\mathcal U|+|\mathcal V|}{2^{n-1}}
   =2\Pr(V\in\F\text{ and }|V\cap P|=1)=a-\widehat f(P).
\]
The two sections are nested downsets, so the contracted family is a downset.

To lift a pair or triple back to \(\F\), remove the new point wherever
it occurs and add \(i\) or \(j\) to each member as its section permits.
If a member \(A\) contains the new point, the rest of \(A\) belongs to
\(\mathcal U\cap\mathcal V\). Lift another member first, then give \(A\)
whichever point of \(P\) the first lift omitted. This covers both \(i,j\).
If the tuple misses the new point, its lift misses at most one of \(i,j\). The union outside \(P\) is unchanged. Lifting thus never
increases the number of uncovered points, so contraction preserves
\(t_2\ge3\) and \(t_3\ge1\).

\step{An intersection bound before and after contraction}
The points missed by a tuple form the intersection of the
complements of its members. Thus both before and after contraction
the family of complements is 3-wise intersecting and pairwise \(3\)-intersecting.
Banerjee's bound~\cite[Theorem~1, pp.~1054--1055]{Ba} gives \(a_P<1/4\) in dimension
\(n-1\) (B31, Section~2.1) and \(a<1/4\) in dimension \(n\)
(B36, just before (16)). More precisely, in dimension \(N\)
the maximum density is \(29/128\) for \(7\le N\le72\).
For odd \(N\ge73\), it is
\[
 \frac14+2^{-N}\left(N-\frac12\binom{N-1}{(N-1)/2}\right)<\frac14.
\]
For even \(N\ge74\), the maximum is the same as at \(N-1\).
To see the strict inequality, note that the binomial coefficient
exceeds \(2N\) at \(N=7\) and that increasing \(N\) by two
multiplies it by \(4N/(N+1)>(N+2)/N\).

\step{The sumset bound}
The two summands in B31 (6) are sections obtained by fixing traces
on a triple. Even-Zohar's sumset bound~\cite[arXiv v2, p.~2, Theorem~1]{EZ}
requires the first summand to span the ambient space affinely and
to have density at most \(3/4\). The second summand need only be nonempty.

The bound \(a_P<1/4\) implies that every pair \(P=\{i,j\}\)
lies in a member of \(\F\). Indeed, if no member contained \(P\),
the two singleton sections would account for all members meeting \(P\).
Then \(a_P=2^{1-n}(d_\F(i)+d_\F(j))\ge1/4\), a contradiction.

Fix a triple \(T\) and \(i\in T\). By downward closure,
\(\{i,x\}\in\F\) for every \(x\in[n]\setminus T\). Thus the
section at \(\{i\}\) contains the empty set and every singleton.
These vectors span the binary vector space on \([n]\setminus T\) affinely.
The section has density at most \(1/2\), since two complementary
sets in it would give members of \(\F\) whose union misses just
the other two points of \(T\). Downward closure also gives a
nonempty section at every two-point trace on \(T\).

\step{Order of the density estimates}
The table gives the successive bounds leading to Lemma~\ref{lem:input-density}.
The estimate for pairs in B59 requires only
\(0.1844<a<0.2065\), so it is available for the moment estimates
that narrow this interval. Those estimates use their own parameters.
In the B73 row the points are ordered by nondecreasing degree.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Input from the supplement & Consequence\\
\midrule
B36, Theorem 1 & \(a<17/80\)\\
B40, Theorem 1, (16) & \(a\notin[0.209,17/80]\), hence \(a<0.209\)\\
B43, Theorem 2 & \(a<0.2065\)\\
\midrule
B45, Theorem 1 & \(a>0.1823\)\\
B46, Theorem 1 (1a), then B48, Theorem 1 (2) & \(a>0.1828\), then \(a>0.1834\)\\
B49, Theorem 1 (2) & \(a>0.1844\)\\
B59, Sections 2--3 & Lemma~\ref{lem:input-pair}, with \(687/20000<3\bar s/5\)\\
B73, (2) & \(a-R_{[d]}>2ad/27\) for some \(1\le d\le13\)\\
B76, assertion 2, then B77, Theorem 1 & \(a>3/16\), then \(a>0.1916\)\\
B78, (1) & \(a>0.195\)\\
\bottomrule
\end{tabular}
\end{center}

The upper bound used in B49, Theorem~1(2), comes from B43,
Theorem~2. It holds in every finite dimension under the other
hypotheses of \eqref{eq:standing}, since we can adjoin free
coordinates as in Section~\ref{sec:setup}. B49 also applies this
bound to the contracted family. Contraction preserves downward
closure and both conditions on uncovered points. Thus if
\(a_P>0.2065\), the degree condition must fail in the contracted
family, so some point has degree less than \(2^{n-1}/16\).
We use this observation when the contracted density is too large
to bound \(-\widehat f(P)=a_P-a\) directly.

\begin{lemma}\label{lem:input-pair}
Under \eqref{eq:standing}, for distinct \(i,j\) we have
\(-\widehat f(\{i,j\})<687/20000\).
\end{lemma}
\begin{proof}
Fix \(P=\{i,j\}\) and put \(p=-\widehat f(P)\).
The density \(a_P=a+p\) of the contracted family is denoted by
\(m\) in B59, Sections~2--3. If \(a_P<7/32\), then \(a>0.1844\) gives
\[
 p<7/32-0.1844=687/20000.
\]
Otherwise \(a_P\ge7/32>0.2065\). By B43, some point of the
contracted family has normalized degree below \(1/16\).
If it is the new point, B59 (3) gives \(p<1/32\).
If it is an old point, B59 (4) gives
\(p<3/16-2^{-n}\delta(\F)-a/2<0.0328\).
Both bounds imply the claim.
\end{proof}

Since \(\bar s=a-1/8\), the bound \(a>0.1844\) already gives
\(687/20000<3\bar s/5\). We can therefore use the bound for pairs
before applying B78.

\subsection{Small coordinate sets and ordered prefixes}
B80, Sections~2--4, proves Lemma~\ref{lem:input-prefix} for
arbitrary coordinate sets of size \(1\le d\le10\). For \(7\le d\le10\),
label the coordinates of \(J\) by \([d]\). After simultaneous right shifts the section at \(\{5,6,7\}\)
has positive density by B40, Theorem~3 (see B80, Section~2). The shifts need not preserve
individual degrees. For \(d=11,12\) the argument no longer guarantees that this section is nonempty.

At lengths ten and thirteen we also need the bounds in
Lemma~\ref{lem:extra}, which apply only to prefixes in nondecreasing
order of degree. To interpret B80, Sections~3--4, recall the
comparison function \(\Lambda\) with
successive slopes \(\sigma,\beta\) from Section~\ref{sec:line}.
In the notation of B80, \(q_j(a)=\Lambda(j)\) and, by \eqref{eq:resample},
\[
 \Phi_J=\mathbb E_C[2\mu_J(C)^2-\mu_J(C)]=a-R_J .
\]
At length ten, B80 gives \(\Phi_{[10]}\le0.1530\) in row 1 of
Table~\ref{tab:parameters} and \(\Phi_{[10]}\le0.1542\) in row 2.
In both cases the bound is \(10\sigma\). At length thirteen, the
first four rows give \(\Phi_{[13]}\le 10\sigma+3\beta\).

\subsection{Three-point sections}
For each triple \(T\), B51 (1) bounds the difference
\(\mu_T(\varnothing)-\mu_T(T)\) between the densities at the empty
and full traces. Since \(\mu_T(T)=w_T\), this gives the first assertion
of Lemma~\ref{lem:input-sections}. If \(T\) is missed, then \(w_T=0\),
so the bound applies directly to \(\mu_T(\varnothing)\).
The second assertion, which prevents four missed triples from sharing
a pair, is the lower bound on the sum of four section densities in
B63, Theorem~1(1).
The sumset argument in B62, Section~2, and B63, Section~3, needs
nine coordinates for an affine basis after we fix six coordinates
and then three more. This explains the reduction to \(n\ge18\).

\section{Complementary pairs, parity and independent sets}\label{app:counts}
Assume \eqref{eq:standing}. Fix a row \([\ell,b]\) of Table~\ref{tab:parameters}
containing \(a\) and a \(d\)-set \(J\), \(d\in\{11,12\}\), as in Section~\ref{sec:constraints}.
Each missed triple \(T\) in \(J\)
contributes \(b_T\) to the weighted count \(B\) and rules out every
trace containing \(T\). We first derive \eqref{eq:triple-mass}
and \eqref{eq:layer-bridge}, then bound the number of possible traces.

For \(0\le t\le d\), write \(Y_t\) for the sum of the Fourier
coefficients of order \(t\) supported on \(J\) and \(W_t\) for the
sum of their squares.
\begin{equation}
 Y_t=\sum_{S\in\binom Jt}\widehat f(S),\qquad
 W_t=\sum_{S\in\binom Jt}\widehat f(S)^2 .\label{eq:sums-J}
\end{equation}
In particular, \(Y_1=\sum_{i\in J}s_i\), where
\(0\le s_i\le a-1/8\le s_*:=b-1/8\).
\subsection{The contribution of a missed triple}
Define \(b_T\) by \eqref{eq:witness} for every triple \(T\subseteq[n]\).
To express it in terms of Fourier squares, we complement outside \(T\)
and take a signed average on \(T\). We shall also need the same average
for sets of size at most two. For any \(T\subseteq[n]\), choose \(Y\) uniformly from
\(2^{[n]\setminus T}\) and let \(\bar Y=([n]\setminus T)\setminus Y\). Put
\[
 g_T(Y)=2^{-|T|}\sum_{C\subseteq T}(-1)^{|C|}f(C\cup Y).
\]
In the expansion of \(f(C\cup Y)\), the character indexed by \(S\)
depends on \(C\) through \(\chi_{S\cap T}(C)\). By orthogonality,
averaging against \(\chi_T(C)\) retains precisely the terms with
\(T\subseteq S\). Thus, as in \cite[Proposition~3.21]{OD},
\[
 g_T(Y)=\sum_{S\supseteq T}\widehat f(S)\chi_{S\setminus T}(Y),
 \qquad \widehat g_T(U)=\widehat f(T\cup U)
 \quad(U\subseteq[n]\setminus T).
\]
Since \(\chi_U(\bar Y)=(-1)^{|U|}\chi_U(Y)\), the inner product
form of Parseval's identity gives
\begin{equation}\label{eq:complement}
 \mathbb E_Y g_T(Y)g_T(\bar Y)
   =\sum_{S\supseteq T}(-1)^{|S|-|T|}\widehat f(S)^2 .
\end{equation}
In the product of the two signed averages on the left, each nonzero
term comes from members \(C\cup Y\) and \(C'\cup\bar Y\) whose union misses precisely
\(T\setminus(C\cup C')\). Since \(t_2\ge3\), all terms vanish for
\(|T|\le2\), and for \(|T|=3\) only \(C=C'=\varnothing\) can occur.
For a triple \(T\), the surviving term is therefore \(2^{-6}\)
times the indicator of \(Y,\bar Y\in\F\), the event in
\eqref{eq:witness}. Thus
\[
 \mathbb E_Y g_T(Y)g_T(\bar Y)=
 \begin{cases}
  0 & (|T|\le2),\\
  2^{-6}b_T & (|T|=3).
 \end{cases}
\]
Summing \eqref{eq:complement} over \(T\in\binom J3\) counts each
index \(S\) with multiplicity \(\binom{|S\cap J|}{3}\). This gives
\eqref{eq:triple-mass} since \((-1)^{|S|-3}=(-1)^{|S|+1}\).
\subsection{Parity identities for Fourier coefficients}\label{identities-for-the-squared-coefficients}

For \(|T|\le2\), the product
\(g_T(Y)g_T(\bar Y)\) vanishes, so the even and odd indices
containing \(T\) contribute equally to the sum of squares.
For singletons, downward closure also lets
us express the first moment in terms of \(Y_1=\sum_{i\in J}s_i\)
from \eqref{eq:sums-J}.

\begin{fact}
Under \eqref{eq:standing}, for every \(J\subseteq[n]\),
\begin{equation}
\begin{aligned}
 \sum_{\substack{S\ne\varnothing\\ |S|\ \mathrm{even}}}\widehat f(S)^2
 &=a/2-a^2,&
 \sum_{|S|\ \mathrm{odd}}\widehat f(S)^2&=a/2,\\
 \sum_S(-1)^{|S|}|S\cap J|\,\widehat f(S)^2
 &=0,&
 \sum_S(-1)^{|S|}\binom{|S\cap J|}{2}\widehat f(S)^2&=0 .
\end{aligned}\label{eq:parity-identities}
\end{equation}
The first moment over odd indices satisfies
\begin{equation}\label{eq:odd-first-moment}
 \frac{Y_1}{4}=\sum_{|S|\ \mathrm{odd}} |S\cap J|\,\widehat f(S)^2 .
\end{equation}
\end{fact}

\begin{proof}
Taking \(T=\varnothing\) in \eqref{eq:complement} shows that the
sums of squared Fourier coefficients over even and odd indices are
equal. By Parseval, the two sums add to \(a\). Removing the constant
term \(a^2\) from the even sum gives the first line of
\eqref{eq:parity-identities}. For the second line, sum
\eqref{eq:complement} first over the singletons in \(J\) and then
over the pairs in \(J\).

For \(i\in J\), downward closure gives
\(g_{\{i\}}(Y)=\tfrac12(f(Y)-f(Y\cup\{i\}))\in\{0,1/2\}\).
Hence \(g_{\{i\}}^2=g_{\{i\}}/2\). Since
\(\mathbb E g_{\{i\}}=s_i\), Parseval and \eqref{eq:complement}
with \(T=\{i\}\) give
\[
 \sum_{\substack{S\ni i\\ |S|\ \mathrm{odd}}}\widehat f(S)^2
 =\sum_{\substack{S\ni i\\ |S|\ \mathrm{even}}}\widehat f(S)^2
 =\tfrac12\mathbb E g_{\{i\}}^2=\tfrac14s_i.
\]
Summing over \(i\in J\) proves \eqref{eq:odd-first-moment}.
\end{proof}

To obtain \eqref{eq:layer-bridge}, compute \(Y_1\) a second way.
On the event \(|V\cap J|=j\), we have
\(\sum_{i\in J}\chi_{\{i\}}(V)=d-2j\). Multiplying by \(f(V)\)
and averaging gives \(Y_1=\sum_{j=0}^d(d-2j)h_j\).

\subsection{Bounding the sum of squares of singleton coefficients}

We need only \(R_J\le r_d(a)\), the weak form of the assumption in Section~\ref{sec:constraints}.
By Lemma~\ref{lem:single}, each \(s_i\) lies in
\([0,\bar s]\), where \(\bar s=a-1/8\). Thus
\(W_1=\sum_{i\in J}s_i^2\le(a-1/8)Y_1\).
The rational linear combination in Appendix~\ref{app:dual} requires a fixed
coefficient of \(Y_1\) throughout \([\ell,b]\). Replacing \(a-1/8\)
by \(s_*=b-1/8\) increases the bound by \((b-a)Y_1\). A uniform
lower bound on \(Y_1\) lets us recover part of this loss.

By \eqref{eq:resample}, the sum of squares over odd indices
\(S\not\subseteq J\) is at most \(R_J/2\). The remaining odd indices
therefore contribute at least \((a-R_J)/2\) by
\eqref{eq:parity-identities}. The singletons in \(J\) contribute
\(W_1\), and every other odd subset of \(J\) has at least three
elements. Thus \eqref{eq:odd-first-moment} yields
\[
 \frac{Y_1}{4}
 \ge W_1+3\left(\frac{a-R_J}{2}-W_1\right)
 =\frac{3(a-R_J)}2-2W_1 .
\]
Substituting \(W_1\le(a-1/8)Y_1\) gives \(8aY_1\ge6(a-R_J)\).
To remove the dependence on \(a\), we bound the two sides at
opposite endpoints of the interval. By \eqref{eq:thresholds},
the slope of \(r_d(a)\) is
\((h-d)/(h-10)\) in the first five rows of Table~\ref{tab:parameters}
and \(1-d/h\) in the others. Both slopes lie in \((0,1)\), so
\(r_d(a)\) and \(a-r_d(a)\) increase on \([\ell,b]\). Hence
\[
 8bY_1\ge8aY_1\ge6(a-R_J)\ge6(a-r_d(a))\ge6(\ell-r_d(\ell)).
\]
Together with the upper bound on each \(s_i\), this gives
\[
 Y_{1,\min}:=\frac{6(\ell-r_d(\ell))}{8b}\le Y_1\le d(a-1/8).
\]
Subtracting \(s_*Y_1\) from both sides of \(W_1\le(a-1/8)Y_1\) and using \(b-a\ge0\) gives
\begin{equation}
 W_1-s_*Y_1\le -(b-a)Y_1\le -(b-a)Y_{1,\min}.\label{eq:singleton-gap}
\end{equation}

\subsection{Independent sets in links and triple systems}

Recall from Section~\ref{counting-independent-sets} that every trace
of \(\F\) on \(J\) is independent in the triple system \(\mathcal M\)
of missed triples. If a trace contains \(i\), deleting \(i\) leaves
an independent set in the link of \(i\). Each link graph has maximum
degree at most three, since every pair lies in at most three edges.
We use a graph bound twice, first to bound the point degrees of
\(\mathcal M\) and then to count its independent sets.

\step{Graphs}
We define an upper bound \(G(N,M,D_0)\) for the number of independent
sets in a graph with \(N\) vertices (including isolated vertices),
\(M\) edges and maximum degree at most \(D_0\). Set
\(G(N,0,D_0)=2^N\) and \(G(N,M,D_0)=0\) if \(2M>ND_0\) or
\(M>\binom N2\). In the remaining cases, choose a vertex \(v\) of
maximum degree \(j\) and split the independent sets \(A\) according to
whether they contain \(v\). With \(x_+=\max\{x,0\}\), define
\begin{equation}
 G(N,M,D_0)=\max_j\Bigl\{
 \underbrace{G(N-1,M-j,j)}_{v\notin A}
 +\underbrace{G(N-j-1,(M-j^2)_+,j)}_{v\in A}\Bigr\}.
 \label{eq:graph-recurrence}
\end{equation}
Since the maximum degree is at least the average degree, we take
the maximum over \(\lceil2M/N\rceil\le j\le\min(D_0,N-1,M)\),
with value zero for an empty range. If \(v\notin A\), delete \(v\)
and its \(j\) incident edges. If \(v\in A\), then \(A\setminus\{v\}\)
avoids all neighbours of \(v\). Deleting \(v\) and its neighbours
removes at most \(j+j(j-1)=j^2\) edges. We may delete further edges
to leave exactly \((M-j^2)_+\) edges. This can only increase the
number of independent sets, and the maximum degree remains at most \(j\).

\step{Point degrees}
For \(i\in J\), the link of \(i\) consists of the pairs
\(T\setminus\{i\}\) with \(i\in T\in\mathcal M\). The degree
condition on \(\F\) forces at least \(1/8\) of the vertex subsets
to be independent in this link. Indeed, conditional on \(i\in V\),
the set \(V\cap(J\setminus\{i\})\) is uniform and must be independent
whenever \(V\in\F\).

Suppose the link has at least thirteen edges. Retain any thirteen,
which together meet at most \(26\) vertices. Deleting edges can
only increase the proportion of independent sets, and adding or
removing isolated vertices leaves it unchanged. We may therefore
take the resulting graph to have exactly \(26\) vertices.
Now \eqref{eq:standing} and \eqref{eq:graph-recurrence} give
\[
 \frac18\le 2^{1-n}d_{\mathcal F}(i)
 =\mathbb P(V\in\mathcal F\mid i\in V)
 \le\frac{G(26,13,3)}{2^{26}}=\frac{31}{256}<\frac18,
\]
a contradiction. Every point of \(\mathcal M\) therefore has degree at
most twelve. Counting incidences gives \(3m\le12d\), so \(m\le4d\).

\step{Triple systems}
With the point degrees bounded, we can apply the same splitting
argument to \(\mathcal M\). Define \(H(N,M,D_0)\) to bound the number
of independent sets in a \(3\)-uniform hypergraph with \(N\) vertices,
\(M\) edges, maximum point degree at most \(D_0\) and maximum pair
degree at most three. Set \(H(N,0,D_0)=2^N\) and
\(H(N,M,D_0)=0\) if \(3M>ND_0\) or \(M>\binom N3\). Otherwise,
splitting the independent sets at a vertex \(v\) of maximum degree
\(j\) gives the recurrence
\begin{equation}
 H(N,M,D_0)=\max_j\Bigl\{
 \underbrace{H(N-1,M-j,j)}_{v\notin A}
 +\underbrace{G(N-1,j,3)}_{v\in A}\Bigr\}.
 \label{eq:hypergraph-recurrence}
\end{equation}
The first term in \eqref{eq:hypergraph-recurrence} accounts for
\(v\notin A\), since deleting \(v\) leaves \(M-j\) edges.
If \(v\in A\), then \(A\setminus\{v\}\) must be independent in the
link of \(v\). Ignoring the hyperedges that avoid \(v\) gives the
second term. The link has \(j\) edges and maximum degree at most
three, so \(2j\le3(N-1)\). Also, \(j\) is at least the average
point degree \(3M/N\). Hence the range of the maximum is
\[
 \lceil3M/N\rceil\le j\le\min(D_0,\lfloor3(N-1)/2\rfloor,M).
\]
As before, an empty range gives zero.

\step{Excluded 4-sets}
For the layer bounds \eqref{eq:layers}, we need separate counts of
excluded triples and 4-sets. The \(m\) edges of \(\mathcal M\) are
all excluded, as are the \(d-3\) extensions of each edge to a 4-set.
To account for overlaps among these extensions, let
\(r_C\) count the edges contained in \(C\in\binom J4\) and
\(c_Q\) the edges containing \(Q\in\binom J2\).
Two distinct edges lie in a common 4-set exactly when they share a
pair. In that case their union is the unique such 4-set, and their
intersection is the shared pair. Hence
\[
 \sum_C r_C=(d-3)m,\qquad
 \sum_C\binom{r_C}2=\sum_Q\binom{c_Q}2\le\sum_Qc_Q=3m,
\]
where \(c_Q\le3\). Inclusion--exclusion gives
\[
 |\{C:r_C>0\}|\ge\sum_C\left(r_C-\binom{r_C}2\right)\ge(d-6)m.
\]

\step{Counts within a group}
Fix a group as in Section~\ref{sec:exclusion} with \(m\in[m_-,m_+]\).
To bound the number of traces uniformly over this range, retain
any \(m_-\) edges of \(\mathcal M\). Each trace in \(\mathcal P\)
remains independent, and the degree bounds still hold. For the
weighted count \(B\le Dm\) we use the other endpoint. Thus
\begin{equation}
 2^{-d}|\mathcal P|\le p_0:=H(d,m_-,12)/2^d,\qquad
 B\le Dm_+ .\label{eq:support-witness}
\end{equation}
Thus \(p_0\) bounds the proportion of the \(2^d\) subsets of \(J\) that occur
as traces. The quantity \(P_0=\mu_J(\varnothing)\) is the density of
\(\F\) among sets avoiding \(J\).
The next appendix uses \(p_0>4r_d(b)\), which Appendix~\ref{app:dual}
verifies for every group.

\section{Further inequalities for the trace bound}\label{app:other}

Fix \(J\in\binom{[n]}d\), a density interval \([\ell,b]\) and a range
\([m_-,m_+]\) for the number of missed triples as in
Section~\ref{sec:constraints}, with \(a\in[\ell,b]\) and \(m\in[m_-,m_+]\).
We use \(R_J\le r_d(a)\) as in Section~\ref{sec:exclusion}.
We seek inequalities that are linear in the squared Fourier coefficients
and the layer differences \(\rho_i\), with coefficients fixed throughout
the group.

\subsection{Odd Fourier indices disjoint from the projection set}\label{two-bounds-for-odd-frequencies-supported-outside-j}

Odd indices disjoint from \(J\) contribute to \(R_J\) but have weight
zero in \eqref{eq:odd-first-moment}. To bound their contribution,
we use the fact that the section at \(C\subseteq J\) vanishes unless
\(C\) belongs to the set \(\mathcal P\) of traces of \(\F\) on \(J\).
By \eqref{eq:support-witness}, \(2^{-d}|\mathcal P|\le p_0\).

Choose \(C\subseteq J\) and \(Y\subseteq[n]\setminus J\) independently
and uniformly, and put \(\bar Y=([n]\setminus J)\setminus Y\).
Averaging \(f(C\cup Y)\) over \(C\) removes precisely the characters
whose indices meet \(J\). To isolate the odd part of the average,
compare its values at \(Y\) and \(\bar Y\). Complementing \(Y\)
multiplies \(\chi_S(C\cup Y)\) by \((-1)^{|S\setminus J|}\).
For example, a character indexed by a pair changes sign if exactly
one of its coordinates lies in \(J\). Among the characters that change sign,
let \(U\) be the sum of squared coefficients of those that survive
the average and \(Z\) the corresponding sum for those that vanish. Thus
\[
 U=\sum_{\substack{S\cap J=\varnothing\\ |S|\ \mathrm{odd}}}\widehat f(S)^2,
 \qquad
 Z=\sum_{\substack{S\cap J\ne\varnothing\\ |S\setminus J|\ \mathrm{odd}}}\widehat f(S)^2.
\]
The support estimate alone bounds \(U\) in terms of \(U+Z\).
For a direct bound in terms of the resampling error, recall that
\(R_J\le r_d(a)\le r_d(b)\) by assumption and the monotonicity
established in the proof of \eqref{eq:singleton-gap}. We also use
\(p_0>4r_d(b)\), verified for every group in Appendix~\ref{app:dual}.
We claim that
\begin{equation}
 U\le p_0(U+Z),\qquad
 U\le\frac{p_0R_J}{2(1+\sqrt{1-2r_d(b)/p_0})}.
 \label{eq:odd-bounds}
\end{equation}

\begin{proof}
For the first inequality in \eqref{eq:odd-bounds}, group the indices
by their part \(Q\) outside \(J\). For each odd set
\(Q\subseteq[n]\setminus J\), the Fourier coefficient of the section
at \(C\) satisfies~\cite[Proposition~3.21]{OD}
\[
 \alpha_Q(C)=\mathbb E_Y f(C\cup Y)\chi_Q(Y)
            =\sum_{A\subseteq J}\widehat f(A\cup Q)\chi_A(C)
\]
and vanishes for \(C\notin\mathcal P\). Applying Cauchy--Schwarz
to \(\mathbf1_{C\in\mathcal P}\alpha_Q(C)\) and then using
\eqref{eq:support-witness} and Parseval, we obtain
\[
 \widehat f(Q)^2=(\mathbb E_C\alpha_Q)^2
 \le 2^{-d}|\mathcal P|\,\mathbb E_C\alpha_Q^2
 \le p_0\sum_{A\subseteq J}\widehat f(A\cup Q)^2 .
\]
Summing over all such \(Q\) gives \(U\le p_0(U+Z)\).

For the second inequality, we compare the change in the average
section under \(Y\mapsto\bar Y\) with the variance within individual
sections. To keep the factor \(p_0\) in both expressions, we use
the following random section \(\mathcal I\). Assign each
\(C\in\mathcal P\) probability \(2^{-d}/p_0\). If \(C\) is chosen,
set \(\mathcal I(Y)=I_C(Y)=f(C\cup Y)\).
Assign the remaining probability, which is nonnegative by
\eqref{eq:support-witness}, to the zero function. Then for each \(Y\),
\[
 \mathbb E_C f(C\cup Y)
 =2^{-d}\sum_{C\in\mathcal P} I_C(Y)
 =p_0\mathbb E_{\mathcal I} \mathcal I(Y).
\]
The smaller of the proportions of zeros and ones in a section
controls both its variance and how often its value changes under
complementation. Write
\[
 \mu=\mathbb E_Y \mathcal I(Y),\qquad L=\min(\mu,1-\mu),\qquad
 \Delta_{\mathcal I}(Y)=\mathcal I(Y)-\mathcal I(\bar Y).
\]
The zero function contributes nothing to the expected conditional
variance. Since \(L(1-L)=\mu(1-\mu)\), \eqref{eq:resample} gives
\(R_J=2p_0\mathbb E[L(1-L)]\).

Subtracting \(\mathbb E_C f(C\cup\bar Y)\) from
\(\mathbb E_C f(C\cup Y)\) cancels the terms of even order and
doubles those of odd order. By Parseval, the mean square of the
difference is \(4U\). To expand the square, take independent copies
\((\mathcal I,L)\) and \((\mathcal I',L')\) and evaluate both
differences at the same uniform \(Y\), independent of both copies.
With independent arguments the expected product would vanish, since
\(\mathbb E_Y\Delta_{\mathcal I}(Y)=0\). We obtain
\[
 \begin{aligned}
 4U&=p_0^2\mathbb E_Y\bigl(\mathbb E_{\mathcal I}\Delta_{\mathcal I}(Y)\bigr)^2
    =p_0^2\mathbb E[\Delta_{\mathcal I}(Y)\Delta_{\mathcal I'}(Y)]\\
   &\le 2p_0^2\mathbb E\min(L,L').
 \end{aligned}
\]
For the inequality, note that \(|\Delta_{\mathcal I}|\le1\). Applying
the triangle inequality first to \(\mathcal I\) and then to
\(1-\mathcal I\) bounds \(\mathbb E_Y|\Delta_{\mathcal I}|\) by both
\(2\mu\) and \(2(1-\mu)\), hence by \(2L\).
For fixed sections, the expected absolute value of the product is
therefore at most \(2\min(L,L')\).

It remains to bound \(q'=\mathbb E\min(L,L')\) in terms of \(R_J\).
Writing \(b'=\mathbb E L\), we have
\(R_J/(2p_0)=b'(1-b')-\operatorname{Var}(L)\).
The gain \(b'-q'\) from taking the minimum will offset this variance.
First, since \(0\le L\le1/2\) and \(L\le2L(1-L)\),
\[
 q'\le b'\le R_J/p_0\le r_d(b)/p_0<1/4.
\]
The identity \(\min(L,L')=(L+L'-|L-L'|)/2\), independence and
\(|L-L'|\le1/2\) give
\[
 \operatorname{Var}(L)=\tfrac12\mathbb E(L-L')^2
 \le\tfrac14\mathbb E|L-L'|=\tfrac12(b'-q').
\]
Combining this bound with \(1-b'-q'>1/2\), we obtain
\[
 q'(1-q')-\frac{R_J}{2p_0}
 =\operatorname{Var}(L)-(b'-q')(1-b'-q')\le0 .
\]
Since \(q'<1/2\), solving the quadratic inequality gives
\[
 q'\le\tfrac12(1-\sqrt{1-2R_J/p_0})
     =\frac{R_J/p_0}{1+\sqrt{1-2R_J/p_0}}.
\]
Substituting in \(U\le p_0^2q'/2\) gives the second bound in
\eqref{eq:odd-bounds}, since replacing \(R_J\) by \(r_d(b)\) under
the square root cannot increase the denominator.
\end{proof}

To obtain rational coefficients valid throughout the group, we
weaken the two bounds in \eqref{eq:odd-bounds} if necessary.
The certificate in Appendix~\ref{app:dual} supplies rational numbers
\(u>0\) and \(z\ge0\) satisfying
\begin{equation}\label{eq:odd-parameters}
 p_0(1+z)\le1,\qquad
 \max(0,p_0/(2u)-1)^2\le1-2r_d(b)/p_0 .
\end{equation}
The first condition gives \(z\le1/p_0-1\), and the second gives
\(p_0/(2u)\le1+\sqrt{1-2r_d(b)/p_0}\). Thus a check using only
rational arithmetic suffices to deduce from \eqref{eq:odd-bounds} that
\[
 Z\ge zU,\qquad U\le uR_J .
\]

\subsection{Sections on four coordinates and monotonicity}\label{inequalities-between-sections}

The layer bounds \eqref{eq:layers} use the traces excluded by
missed triples. A 4-set that does occur as a trace also gives
information, since it limits the density of members avoiding that
4-set. We first sum these restrictions over the 4-sets in \(J\).
We then compare pairs of sections using monotonicity.

\subsubsection{Fourier coefficients on a 4-set}\label{coefficients-on-a-four-set}

For \(C\in\binom J4\), recall that \(w_C=\mu_C(C)\) is the density
of \(\F\) among sets containing \(C\). Suppose \(w_C>0\). If two
members avoiding \(C\) were complementary in \([n]\setminus C\),
then together with a member containing \(C\) they would cover \([n]\).
Thus at most one set in each complementary pair belongs to \(\F\),
so \(\mu_C(\varnothing)\le1/2\). To record which 4-sets give this
bound, put
\[
 u_C=\mathbf1_{w_C>0},\qquad M_4=\sum_C u_C.
\]
Downward closure gives \(w_C>0\iff\mu_J(C)>0\), so \(M_4\) counts
the 4-sets that occur as traces on \(J\). To compare the two
densities obtained by fixing only the coordinates in \(C\), apply
\eqref{eq:section-expansion} to the empty and full traces on \(C\).
This gives
\[
 \mu_C(\varnothing)=\sum_{S\subseteq C}\widehat f(S),\qquad
 w_C=\mu_C(C)=\sum_{S\subseteq C}(-1)^{|S|}\widehat f(S).
\]
Subtracting the second expansion from the first cancels all terms
of even order and doubles those of orders one and three. For \(u_C=1\),
\begin{equation}
 \sum_{i\in C}s_i+\sum_{T\in\binom C3}\widehat f(T)
 =\frac{\mu_C(\varnothing)-w_C}{2}\le\frac14-\frac{w_C}{2}. \label{eq:four-odd}
\end{equation}

\step{Counting incidences}
Summing \eqref{eq:four-odd} over the 4-sets that occur as traces gives
\[
 0\ge\sum_Cu_C\left(\sum_{i\in C}s_i
       +\sum_{T\in\binom C3}\widehat f(T)+\frac{w_C}{2}-\frac14\right).
\]
We seek a lower bound for the whole sum in terms of the layer
probabilities \(h_j\) from Section~\ref{counting-independent-sets}
and the Fourier coefficients. Since \(u_C\ge\mu_J(C)\), we have
\(M_4\ge\sum_C\mu_J(C)=2^dh_4\). We will use this bound once we
have collected all terms in \(M_4\).

The sum of the \(w_C\) receives contributions from every layer of
size at least four. Each fixed \(C\) is contained in \(V\) with
probability \(1/16\).
Counting the 4-sets in \(V\cap J\) when \(V\in\F\) gives
\[
 \sum_Cu_Cw_C=\sum_Cw_C
   =16\sum_C\mathbb P(V\in\F,\ C\subseteq V)
   =16\sum_{j=0}^d\binom j4h_j .
\]
To bound the singleton terms from below, write
\(s_i=s_*-(s_*-s_i)\), where \(s_*=b-1/8\).
Each nonnegative difference \(s_*-s_i\) occurs at most
\(\binom{d-1}3\) times, so
\[
 \begin{aligned}
 \sum_Cu_C\sum_{i\in C}s_i
 &=4s_*M_4-\sum_{i\in J}(s_*-s_i)\sum_{C\ni i}u_C\\
 &\ge4s_*M_4-\binom{d-1}3(ds_*-Y_1).
 \end{aligned}
\]

\step{Triple coefficients}
For the triple terms we need a lower bound that works for either
sign of \(\widehat f(T)\). We separate the factors \(u_C\) and
\(\widehat f(T)\) by bounding the product of their deviations from
two constants. Choose
\(q,\gamma\in\mathbb R\) and \(\lambda>0\) independently of the
parameters in Appendix~\ref{app:moment}. For each \(T\in\binom C3\), write
\[
 u_C\widehat f(T)=q u_C+\gamma(\widehat f(T)-q)
                   +(u_C-\gamma)(\widehat f(T)-q).
\]
The parameter \(\lambda\) controls the relative weights of the
two squared deviations. Completing the square gives
\[
 (u_C-\gamma)(\widehat f(T)-q)
 \ge-\frac{\lambda}{4}(u_C-\gamma)^2
    -\frac{1}{\lambda}(\widehat f(T)-q)^2.
\]
Substitute this bound into the expression for \(u_C\widehat f(T)\)
and sum over all pairs \(T\subset C\subseteq J\) with \(|T|=3\)
and \(|C|=4\). Including the pairs with \(u_C=0\) leaves the left
side unchanged and gives uniform multiplicities on the right.
Each \(C\) occurs four times and each \(T\) occurs \(d-3\) times. Recall that
\(N_j=\binom dj\) and that \(Y_3,W_3\) in \eqref{eq:sums-J} are
the sums of the triple coefficients and of their squares,
respectively. Expanding and using \(u_C^2=u_C\), we obtain
\begin{equation}
 \begin{aligned}
 \sum_C u_C\sum_{T\in\binom C3}\widehat f(T)
 \ge{}&4qM_4+\gamma(d-3)(Y_3-N_3q)\\
 &-\frac{d-3}{\lambda}(W_3-2qY_3+N_3q^2)
   -\lambda\{(1-2\gamma)M_4+\gamma^2N_4\}.
 \end{aligned}\label{eq:incidence-bound}
\end{equation}

\step{Eliminating the count of 4-sets}
Substituting the incidence counts, the singleton estimate and
\eqref{eq:incidence-bound} into the sum of \eqref{eq:four-odd} gives
\[
 \begin{aligned}
 0&\ge\underbrace{\bigl(4s_*+4q-\tfrac14-\lambda(1-2\gamma)\bigr)}_{=:\,\alpha}
    M_4-\binom{d-1}3(ds_*-Y_1)+8\sum_{j=0}^d\binom j4h_j\\
  &\qquad+\gamma(d-3)(Y_3-N_3q)
      -\frac{d-3}{\lambda}(W_3-2qY_3+N_3q^2)-\lambda\gamma^2N_4.
 \end{aligned}
\]
We can now eliminate \(M_4\) whenever its coefficient \(\alpha\)
is positive. Replacing \(\alpha M_4\) by its lower bound
\(\alpha\,2^dh_4\) and moving the constants to the right gives
\begin{equation}\label{eq:four-set-row}
\begin{aligned}
 &(4s_*+4q-1/4-\lambda(1-2\gamma))\,2^dh_4+\binom{d-1}3Y_1+8\sum_j\binom j4h_j
  \\
 &\quad+\gamma(d-3)Y_3-\frac{d-3}{\lambda}(W_3-2qY_3)\\
 &\hspace{8mm}\le \binom{d-1}3ds_*+\frac{d-3}{\lambda}N_3q^2
        +\lambda\gamma^2N_4+\gamma(d-3)N_3 q .
\end{aligned}
\end{equation}
Appendix~\ref{app:dual} checks \(\lambda>0\) and \(\alpha>0\) for every
choice of \(q,\lambda,\gamma\) used in \eqref{eq:four-set-row}.

\subsubsection{Correlations between sections}\label{section-correlations-on-the-same-outside-cube}

We use downward closure twice, first to compare sections at \(C\)
and \(C\triangle Q\) evaluated at the same point outside \(J\),
then to compare a first difference with its translate by \(Q\).
In both cases, summing over \(Q\) of a given size yields coefficients
that depend only on intersection sizes.

The map \(V\mapsto V\triangle Q\) multiplies \(\chi_S(V)\) by
\((-1)^{|S\cap Q|}\). If \(A\) is an \(r\)-set and \(j=|S\cap A|\),
there are \(\binom ji\binom{r-j}{t-i}\) sets \(Q\in\binom At\)
with \(|S\cap Q|=i\). Summing the signs gives the Krawtchouk
polynomial~\cite[Exercise~5.28]{OD}
\[
 \sum_{Q\in\binom At}(-1)^{|S\cap Q|}
 =K_t^{(r)}(j):=\sum_{i=0}^t(-1)^i\binom ji\binom{r-j}{t-i}
 \qquad(0\le j,t\le r),
\]
where binomial coefficients outside their usual range are zero.

\step{Covariances of sections}
Write \(V=C\cup Y\), where \(C\subseteq J\) and
\(Y\subseteq[n]\setminus J\) are independent and uniform.
For fixed \(C,Q\subseteq J\), the sections at \(C\) and
\(C\triangle Q\) are both decreasing in \(Y\). Their covariance is
nonnegative by Harris's inequality~\cite[arXiv v3, Lemma~1]{BR}. Averaging
over \(C\) and applying the inner product form of Parseval's
identity gives
\[
 \begin{aligned}
 0&\le\mathbb E_C\operatorname{Cov}_Y
   \bigl(f(C\cup Y),f((C\triangle Q)\cup Y)\bigr)\\
  &=\mathbb E_V f(V)f(V\triangle Q)
    -\mathbb E_C \mu_J(C)\mu_J(C\triangle Q)\\
  &=\sum_S(-1)^{|S\cap Q|}\widehat f(S)^2
    -\sum_{S\subseteq J}(-1)^{|S\cap Q|}\widehat f(S)^2 .
 \end{aligned}
\]
The second sum, obtained from \eqref{eq:section-expansion}, cancels exactly
the terms with \(S\subseteq J\), leaving the indices that contribute to \(R_J\). Summing over
\(Q\in\binom Jt\) gives
\begin{equation}
 \sum_{S\not\subseteq J}K_t^{(d)}(|S\cap J|)\,\widehat f(S)^2\ge0
 \qquad(0\le t\le d). \label{eq:covariance}
\end{equation}

\step{Products of first differences}
To obtain a bound that also involves indices supported on \(J\),
fix \(i\in J\) and choose \(Y\) uniformly from
\(2^{[n]\setminus\{i\}}\), allowing the other coordinates of \(J\) to vary.
By downward closure, the first difference used in
Section~\ref{identities-for-the-squared-coefficients} satisfies
\[
 g_{\{i\}}(Y)=\tfrac12\bigl(f(Y)-f(Y\cup\{i\})\bigr)\ge0 .
\]
Its Fourier coefficient at \(S\setminus\{i\}\) is \(\widehat f(S)\)
whenever \(i\in S\). The first difference and all its translates are
nonnegative, so Parseval gives, for \(Q\subseteq J\setminus\{i\}\),
\[
 0\le\mathbb E_Y g_{\{i\}}(Y)g_{\{i\}}(Y\triangle Q)
 =\sum_{S\ni i}(-1)^{|S\cap Q|}\widehat f(S)^2 .
\]
Summing over \(Q\in\binom{J\setminus\{i\}}t\) replaces the sign by
\(K_t^{(d-1)}(|S\cap J|-1)\). Summing over \(i\in J\) counts
each \(S\) exactly \(|S\cap J|\) times, yielding
\begin{equation}
 \sum_{S:S\cap J\ne\varnothing}|S\cap J|\,
 K_t^{(d-1)}(|S\cap J|-1)\,\widehat f(S)^2\ge0
 \qquad(0\le t<d). \label{eq:differences}
\end{equation}
Only sets \(S\) meeting \(J\) occur, so the argument of \(K_t^{(d-1)}\)
always lies between \(0\) and \(d-1\).

\subsection{Coefficient sums and layer probabilities}
The sums \(Y_1\) and \(Y_3\) in \eqref{eq:four-set-row} involve the
Fourier coefficients themselves. The Krawtchouk polynomials above
allow us to express every \(Y_t\) in terms of the
layer probabilities \(h_j=\mathbb P(V\in\F,\ |V\cap J|=j)\).
Indeed, by \eqref{eq:sums-J},
\[
 \begin{aligned}
 Y_t
 &=\mathbb E_V\!\left[f(V)\sum_{S\in\binom Jt}\chi_S(V)\right]\\
 &=\mathbb E_V\!\left[f(V)K_t^{(d)}(|V\cap J|)\right]
 =\sum_{j=0}^d h_j K_t^{(d)}(j).
 \end{aligned}
\]
For \(t=1\), we have \(K_1^{(d)}(j)=d-2j\). Together with
\eqref{eq:odd-first-moment}, this proves \eqref{eq:layer-bridge}.
To obtain row \(\mathrm G\) in Appendix~\ref{app:dual}, move the sum
of squared Fourier coefficients to the left and substitute
\(h_j=2^{-d}N_j\sum_{i=j}^d\rho_i\), where \(\rho_i=P_i-P_{i+1}\)
is the difference between consecutive conditional layer densities.

For higher orders we use an inequality to relate \(Y_t\) to the sum
\(W_t\) of squared coefficients. To keep the dependence on both
quantities linear, we compare each coefficient with a fixed
number \(\xi\). Expanding
\(\sum_{S\in\binom Jt}(\widehat f(S)-\xi)^2\ge0\) gives
\begin{equation}\label{eq:layer-square}
 2\xi Y_t-W_t\le N_t\xi^2\qquad(\xi\in\mathbb R,\ 0\le t\le d).
\end{equation}
The certificate uses \eqref{eq:layer-square} only for \(2\le t\le d\).

\section{Verification of the rational combinations}\label{app:dual}
We verify Lemma~\ref{lem:rational} one group at a time.
Each group specifies a row \([\ell,b]\) of Table~\ref{tab:parameters},
a length \(d\in\{11,12\}\) and an interval \([m_-,m_+]\) for the
number \(m\) of missed triples. The certificate gives a rational
multiplier for each equality or inequality used in the group.
We call these equalities and inequalities \emph{rows}. Each variable
defines a column listing its coefficients in the rows.

The same multipliers must work for all \(a\in[\ell,b]\) and
\(m\in[m_-,m_+]\). We therefore write each row with fixed coefficients
on the left, allowing only the right side to depend on \(a\).
For example, \(W_1\le(a-1/8)Y_1\) gives
\(W_1-s_*Y_1\le-(b-a)Y_1\), where \(s_*=b-1/8\).
Since \(b-a\ge0\), replacing \(Y_1\) on the right by its lower bound
\(Y_{1,\min}=6(\ell-r_d(\ell))/(8b)\) from Appendix~\ref{app:counts}
preserves the inequality.

Summing the rows with the given multipliers yields coefficients
\(c_S\) of \(\widehat f(S)^2\) and \(b_i\) of \(\rho_i\), and a right
side \(J_0(a)\). As in Section~\ref{sec:exclusion}, we adjoin zero
to each list of coefficients and let \(\eta\) be the sum of the two
minima. We check that \(J_0(a)\) lies below \(\eta\) by at least the
claimed amount throughout \([\ell,b]\). This gives the contradiction
\[
 \eta\le
 \sum_{S\ne\varnothing}c_S\widehat f(S)^2+\sum_{i=0}^d b_i\rho_i
 \le J_0(a)<\eta .
\]

\step{Layer differences}
The variables are \(\widehat f(S)^2\) for \(S\ne\varnothing\) and
\(\rho_i=P_i-P_{i+1}\) for \(0\le i\le d\), with \(P_{d+1}=0\).
By the deletion argument in Section~\ref{counting-independent-sets},
the conditional layer densities \(P_i\) are nonincreasing in \(i\).
Telescoping gives
\[
 \rho_i\ge0,\qquad \sum_{i=0}^d\rho_i=P_0\le1,\qquad
 h_j=2^{-d}\binom dj\sum_{i=j}^d\rho_i .
\]
Setting \(\rho_i=1\) and all other variables to zero gives the column
for \(\rho_i\). Then \(P_j=\mathbf1_{j\le i}\), so only layers \(j\le i\)
contribute. In the expansion \(Y_t=\sum_j h_j K_t^{(d)}(j)\) from
Appendix~\ref{app:other}, the coefficient of \(\rho_i\) is therefore
\(2^{-d}\sum_{j=0}^i\binom dj K_t^{(d)}(j)\).
In particular, \eqref{eq:layer-square} relates a linear form in the
\(\rho_i\) to the sum of squares \(W_t\). We use it only for
\(2\le t\le d\), so the constant Fourier coefficient is never a variable.

\step{Coverage of the count intervals}
The bound on point degrees in Appendix~\ref{app:counts} gives
\(0\le m\le4d\). For each \(d\), the verifier checks all twelve
density intervals against Table~\ref{tab:parameters}. For each density
interval the verifier checks that its \(L\) count intervals are nonempty
and partition the integers from \(0\) to \(4d\). For the latter it checks
\[
 m_-^{(1)}=0,\quad
 m_-^{(j+1)}=m_+^{(j)}+1\ (1\le j<L),\quad m_+^{(L)}=4d .
\]
The upper endpoint gives \(B\le Dm_+\). By \eqref{eq:support-witness} the lower endpoint gives
\(2^{-d}|\mathcal P|\le p_0=2^{-d}H(d,m_-,12)\). Thus \(p_0\) bounds the fraction of all
subsets of \(J\) that occur as traces, whereas \(P_0\) is the conditional
density at the empty trace.

For each group the verifier checks \(p_0>4r_d(b)\) and
\eqref{eq:odd-parameters} for the supplied values of \(u,z\).
These checks justify the rows \(Z\ge zU\) and \(U\le uR_J\).
For every choice of \(q,\lambda,\gamma\) in \eqref{eq:four-set-row},
it also checks
\(\lambda>0\) and \(\alpha=4s_*+4q-1/4-\lambda(1-2\gamma)>0\).

\Needspace{12\baselineskip}
\subsection*{Rows used by the verifier}

\step{Fourier indices}
In every row the coefficient of \(\widehat f(S)^2\) depends on \(S\)
only through three integers. For \(S\ne\varnothing\), put \(k=|S\cap J|\),
\(e=\mathbf1_{S\not\subseteq J}\) and \(p=|S|\bmod 2\).
For any function \(v\) of these three integers, write
\([v]=\sum_{S\ne\varnothing}v(k,e,p)\widehat f(S)^2\).
For example, \(W_t=[\mathbf1_{e=0,k=t}]\) for \(t>0\).
Since \(|S\setminus J|\) has parity \((p+k)\bmod 2\), the sums
in Appendix~\ref{app:other} are
\(U=[\mathbf1_{e=1,k=0,p=1}]\) and
\(Z=[\mathbf1_{e=1,k>0,k+p\,\mathrm{odd}}]\).

\step{Scaling and signs}
The section \emph{Reading the exclusion data} in \texttt{REPLAY.md}
describes the B81 data. The density intervals are indexed from zero,
so index \(0\) corresponds to row 1 of Table~\ref{tab:parameters}.
To recover the rational values, divide the stored density endpoints
and values of \(u,z\) by \(10^7\) and the stored multipliers by
\(10^{10}\). The count bounds \(m_-,m_+\) are integers.

The first column of the following table lists the row labels used
in the data. Rows E, O, A, B, H and G are equalities, so their
multipliers may have either sign. The first four follow from
\eqref{eq:parity-identities}, with the signs reversed in A and B.
Row H sums the layer probabilities, and row G uses
\eqref{eq:layer-bridge}. Throughout the table we use
\(Y_1=[4kp]\) by \eqref{eq:odd-first-moment}, \(s_*=b-1/8\) and
\(D=(12/25)^2\).
In all remaining rows the right side is an upper bound, so the
multipliers must be nonnegative.

\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Row & Left side & Right side\\
\midrule
E, O & \([1-p]\), \([p]\) & \(a/2-a^2\), \(a/2\) \\
A, B & \([k(2p-1)]\), \([\binom k2(2p-1)]\) & \(0\), \(0\) \\
H, G & \(\sum_jh_j\), \(\sum_j h_j K^{(d)}_1(j)-[4kp]\) & \(a\), \(0\) \\
P & \(W_1-s_*[4kp]\) & \(-(b-a)Y_{1,\min}\) by \eqref{eq:singleton-gap}\\
X & \([4kp]\) & \(d(a-\tfrac18)\)\\
R & \([2e]\) & \(r_d(a)\)\\
U, Z & \(U-u[2e]\), \(zU-Z\) & \(0\), \(0\) \\
M & \(B=64[\binom k3(2p-1)]\) by \eqref{eq:triple-mass} & \(Dm_+\) \\
L & \(\sum_i\rho_i\) & \(1\) \\
T, S & Left sides in \eqref{eq:layers} & \(N_3,N_4\) \\
o & Left side in \eqref{eq:four-set-row} & Right side in \eqref{eq:four-set-row} \\
e, g & Negatives of the left sides in \eqref{eq:covariance}, \eqref{eq:differences} & \(0,0\) \\
k & Left side in \eqref{eq:layer-square} & \(N_t\xi^2\) \\
\bottomrule
\end{tabular}
\end{center}
Row R uses \(R_J=[2e]\) from \eqref{eq:resample} and the weak form
of the inequality \(R_J<r_d(a)\). A row omitted from the data for
a group has multiplier zero in that group.

\step{Reading the labels}
To form row \(o\), the verifier substitutes \(Y_1=[4kp]\) and
\(Y_3=\sum_j h_j K_3^{(d)}(j)\) into \eqref{eq:four-set-row}. Expressing
\(Y_1\) in terms of the layer probabilities instead would add
\(\binom{d-1}{3}\) times row G to this row.

The three integers after \(o\) give \(1000q,1000\lambda,1000\gamma\).
The two after \(\mathrm{k}\) give \(t,1000\xi\). For example, in the
first group of row 2 for \(d=11\), the labels \texttt{k6\_2} and
\texttt{o-1\_40\_400} specify \((t,\xi)=(6,0.002)\) and
\((q,\lambda,\gamma)=(-0.001,0.040,0.400)\), respectively.

In \(e_t\) and \(g_t\), the subscript \(t\) is the number of coordinates
flipped in \eqref{eq:covariance} and \eqref{eq:differences},
respectively. In row \(g_t\) the coefficient is zero for \(k=0\), so
the verifier evaluates the polynomial in \eqref{eq:differences}
only for \(k\ge1\).

\step{Computing column entries}
Row G involves both kinds of variables.
By \eqref{eq:layer-bridge}, the term \(\sum_j h_j K_1^{(d)}(j)\)
contributes \(2^{-d}\sum_{j=0}^i\binom dj(d-2j)\) to the column
for \(\rho_i\), while \(-[4kp]\) contributes \(-4kp\) to the column
for \(\widehat f(S)^2\).

For another example, set \(\rho_3=1\) and all other variables to zero.
Then \(2^dh_3=N_3\), \(h_4=0\) and \(B=0\) by \eqref{eq:triple-mass}.
The entries in this column are therefore \(N_3\) in row T and zero
in row S. The basis vector on which we evaluate the linear forms need
not correspond to a family.

\step{Lower bound for the combined left side}
To find \(c_S\) or \(b_i\), we multiply each entry in the corresponding
column by its row multiplier and sum. Columns with the same
\((k,e,p)\) agree in every row, so one calculation suffices for each
type. For \(S\subseteq J\), \(k\) determines the parity \(p\).
For \(S\not\subseteq J\), both parities occur for each \(k\), since
\(n-d\ge2\) allows us to choose one or two points outside \(J\).
\[
\begin{array}{@{}lll@{}}
\toprule
\text{variable} &\text{indices specifying a column}&\text{types}\\
\midrule
 \widehat f(S)^2,\ S\not\subseteq J & |S\cap J|,\ |S|\bmod 2 &2(d+1)\\
 \widehat f(S)^2,\ \varnothing\ne S\subseteq J & |S| &d\\
 \rho_i &i=0,\ldots,d &d+1\\
\bottomrule
\end{array}
\]
There are \(3d+2\) column types for the squared Fourier coefficients.
By Parseval, \(\sum_{S\ne\varnothing}\widehat f(S)^2=a-a^2\le1\),
and by telescoping, \(\sum_i\rho_i=P_0\le1\). The variables in each
list serve as nonnegative weights on the corresponding coefficients.
Assigning the remaining weight to zero gives a convex combination
in each case. Thus even if rounding the multipliers leaves small
negative coefficients, the combined left side is bounded below by
\[
 \eta=\min\{0,\min_{S\ne\varnothing}c_S\}+\min\{0,\min_{0\le i\le d}b_i\}.
\]

\step{Upper bound for the combined right side}
The multipliers are constant on \([\ell,b]\), and \(r_d(a)\) is
affine there. Only row E has a quadratic term on the right.
Thus \(J_0(a)\) has degree at most two. We use its values at the
endpoints and midpoint to bound it from above on the whole interval by
\begin{equation}
        \max\left\{J_0(\ell),\
         2J_0((\ell+b)/2)-\tfrac12(J_0(\ell)+J_0(b)),\ J_0(b)\right\}.           \label{eq:dual-bernstein}
\end{equation}
Indeed, for \(t=(a-\ell)/(b-\ell)\), take the weighted sum of the
three quantities in \eqref{eq:dual-bernstein} with weights
\((1-t)^2\), \(2t(1-t)\) and \(t^2\), respectively. This quadratic
agrees with \(J_0\) at both endpoints and the midpoint, hence
throughout the interval. The three quantities are therefore the
Bernstein coefficients of \(J_0\) in degree two. Since the weights
are nonnegative and sum to one, the largest coefficient bounds
\(J_0(a)\) from above.

\Needspace{15\baselineskip}
\subsection*{Verification for one group}

Take \(d=11\), \(a\in[0.195,0.1958]\) and \(0\le m\le15\). The
certificate gives \(p_0=H(11,0,12)/2^{11}=1\), \(u=19834/78125\)
and \(z=0\). Here \(s_*=177/2500\),
\(r_{11}(a)=59(a-153/1000)/84\) and \(Y_{1,\min}=4965/7832\).
The table lists the numerators of the nonzero multipliers with
common denominator \(10^{10}\). Only equalities have negative multipliers.
\begin{center}\small
\begin{tabular}{@{}lr@{\qquad}lr@{}}
\toprule
Row & Numerator & Row & Numerator\\
\midrule
E & \(8533333333333\) & R & \(4987281408000\)\\
O & \(-13440000000000\) & U & \(7040000000000\)\\
A & \(6834747474747\) & \(g_9\) & \(59797979798\)\\
B & \(-3012525252525\) & \(g_{10}\) & \(583434343434\)\\
P & \(6400000000000\) & M & \(10000000000\)\\
X & \(799786666667\) & &\\
\bottomrule
\end{tabular}
\end{center}
\step{Lower bound for the combined left side}
Consider the column for \(\widehat f(S)^2\) with \(S\subseteq J\)
and \(|S|=10\), so \((k,e,p)=(10,0,0)\). Its only nonzero entries
in the selected rows are
\[
\begin{array}{c|rrrrrr}
\text{row}&\mathrm E&\mathrm A&\mathrm B&g_9&g_{10}&\mathrm M\\
\hline
\text{coefficient}&1&-10&-45&-80&10&-7680 .
\end{array}
\]
The entry in row M is \(-64\binom{10}{3}\) because \(|S|\) is even.
For rows \(g_9\) and \(g_{10}\), substitute \(K^{(10)}_9(9)=8\) and
\(K^{(10)}_{10}(9)=-1\) into \eqref{eq:differences} and reverse the
signs. Writing \(\lambda_r\) for the multiplier of row \(r\) gives
\[
 \lambda_{\mathrm E}-10\lambda_{\mathrm A}-45\lambda_{\mathrm B}
 -80\lambda_{g_9}+10\lambda_{g_{10}}-7680\lambda_{\mathrm M}
 =-12/10^{10}.
\]
This is the smallest combined coefficient \(c_S\).
For \(S\not\subseteq J\), the minima over even and odd sets are
\(-3/10^{10}\) and \(0\), respectively. None of the selected rows
involves a layer difference, so all layer coefficients vanish.
Since the squared Fourier coefficients sum to at most one, the
combined left side is at least \(\eta=-3/2500000000\).

\step{Upper bound for the combined right side}
Only rows E, O, P, X, R and M contribute to \(J_0(a)\). In this
order, their right sides are
\[
 a/2-a^2,\quad a/2,\quad -(b-a)Y_{1,\min},\quad
 11(a-1/8),\quad r_{11}(a),\quad 15(12/25)^2.
\]
We multiply by the corresponding \(\lambda_r\) and sum to obtain
\(J_0(a)\). Comparing the largest Bernstein coefficient in
\eqref{eq:dual-bernstein} with \(\eta\) gives
\[
 J_0(a)\le-\frac{26161326038044471}{1750000000000000000},
 \qquad
 \eta-J_0(a)\ge\frac{26161323938044471}{1750000000000000000}>0.014949 .
\]
Thus \(R_J<r_{11}(a)\) is impossible for this group. The optional
script \texttt{exclusion\_example\_v3.py} checks this calculation
directly from the displayed rows.

\step{Verification over all groups}
We repeat the calculation with the appropriate multipliers for each
remaining group. 
\begin{center}
\begin{minipage}{\linewidth}
\small
The table counts the columns over all groups of a given length \(d\).
For example, \(35(3\cdot11+2)=1225\).
The last column gives the minimum over these groups of
\(\lfloor 10^6(\eta-\text{upper bound in \eqref{eq:dual-bernstein}})\rfloor\).
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
\(d\) & Groups & Columns for squared coefficients & \(\rho\) columns & Gap\\
\midrule
\(11\) & \(35\) & \(1225\) & \(420\) & \(14949\) \\
\(12\) & \(34\) & \(1292\) & \(442\) & \(32797\) \\
\bottomrule
\end{tabular}
\end{center}
Dividing the last column by \(10^6\) gives the two lower bounds in
Lemma~\ref{lem:rational}. Both are positive, so \(R_J\ge r_d(a)\)
for both lengths and every \(J\).
\end{minipage}
\end{center}

\section{The weighted moment inequality and tangent bounds}\label{app:moment}

By \eqref{eq:budget}, the proposed upper bound \(Y\) in \eqref{eq:two-rate}
limits the total loss in replacing \(A_S^3\) by \(m_S A_S^2\) for
\(S\ne\varnothing\). We prove Lemma~\ref{lem:moment-bound} by showing
that the negative coefficients force a larger loss. Comparing the
two bounds gives a family of quartic inequalities in the singleton
coefficients. In each row of Table~\ref{tab:parameters}, once the
density \(a\) and the weighted sum \(x\) of the singleton coefficients
are fixed, we use tangents to contradict one such inequality.

\subsection{Squares at neighbouring indices}\label{sec:neighbours}
Inserting a character into the average that gives \eqref{eq:cubic}
shifts one of the three Fourier indices. In this calculation let
\(X,Y\) denote independent uniform subsets of \([n]\) and put
\(Z=[n]\setminus(X\triangle Y)\).
Multiplying the pointwise identity \(f(X)f(Y)f(Z)=0\) by \(\chi_D(X)\)
for any \(D\subseteq[n]\) and taking expectations gives
\[
 0=\mathbb E[\chi_D(X)f(X)f(Y)f(Z)]
   =\sum_S(-1)^{|S|}\widehat f(S\triangle D)\widehat f(S)^2.
\]
Indeed, \(\chi_S(Z)=(-1)^{|S|}\chi_S(X)\chi_S(Y)\), so orthogonality
forces the first two Fourier indices to be \(S\triangle D\) and \(S\).
For \(D=\varnothing\) we recover \eqref{eq:cubic}, the identity for \(k=3\)
in Frankl and Wang~\cite[(3.2) and Section~4, p.~5]{FW}. For \(D=\{i\}\),
the sign \((-1)^{|S|}\) is precisely that in \(A_{S\triangle\{i\}}\), so
\[
 \sum_S A_S^2 A_{S\triangle\{i\}}=0.
\]
The terms with \(S=\varnothing,\{i\}\) are \(a^2s_i,-as_i^2\),
respectively. Removing them and setting \(T=S\triangle\{i\}\) gives
\eqref{eq:negative}.

If \(s_i>0\), the right side of \eqref{eq:negative} is positive
since \(a-s_i\ge1/8\). Only negative coefficients \(A_T\) can
contribute positively on the left. To compare their contributions
with the loss in \eqref{eq:budget}, we group the terms by \(T\).
For arbitrary weights \(0\le p_i\le1\), let \(D_T\) be the weighted
sum of squares at the neighbours of \(T\),
\[
 D_T=\sum_i p_i s_i A_{T\triangle\{i\}}^2 .
\]
Multiply \eqref{eq:negative} by \(p_i s_i\) and sum over \(i\).
Since \(A_{\{i\}}=s_i\ge0\), every nonempty \(T\) with \(A_T<0\)
has size at least two. Each such \(T\) occurs for every \(i\) in
\eqref{eq:negative}. Dropping the nonpositive terms yields
\[
 a\sum_i p_i s_i^2(a-s_i)\le
 \sum_{\substack{T\ne\varnothing\\ A_T<0}}|A_T|\,D_T.
\]

For each \(T\) in this sum, the loss in \eqref{eq:budget} is at
least \(m_T A_T^2\). To relate this quantity to \(|A_T|D_T\),
we use \(m_T\ge |A_T|>0\) and complete a square. For any \(g>0\),
\[
 0\le \frac{(m_T|A_T|-gD_T)^2}{m_T}
     =m_T A_T^2-2g|A_T|D_T+\frac{g^2}{m_T}D_T^2.
\]
Summing gives a total loss of at least
\(2ga\sum_i p_i s_i^2(a-s_i)-\sum_{T\ne\varnothing,\,A_T<0} g^2D_T^2/m_T\).
Expanding \(D_T^2\) gives fourth powers and products of squares at
indices with a common neighbour \(T\). In Section~\ref{sec:moment-derivation}
we adjust the weights in \(D_T\) to account for the positive
coefficients as well.

\subsection{The weighted moment inequality}
For arbitrary \(p_i\in[0,1]\), we estimate the loss in terms of
the first four weighted moments of the \(s_i\). Fix the density
\(a\), total weight \(h=\sum_i p_i\) and first moment
\(x=\sum_i p_i s_i\). The second, third and fourth moments occur together
as \(\sum_i p_i F(s_i)\) for a single quartic \(F\).

We call a triple
\((B_0,\theta,F)\) \emph{admissible} if it arises from the formulas
and inequalities in Section~\ref{sec:parameters}. Here \(B_0\)
is the constant term and the coefficient of \(Y\) is \(-\theta\).

\Needspace{10\baselineskip}
\begin{lemma}\label{lem:weighted-moment}
Assume \eqref{eq:standing}, \(0<\bar s=a-1/8\le0.0815\), and
\(-\widehat f(\{i,j\})\le3\bar s/5\) for distinct \(i,j\).
Order the singleton coefficients \(s_i=\widehat f(\{i\})\) so that
\(s_0=\bar s\ge s_1\ge\cdots\ge s_n\ge s_{n+1}=0\).
For \(0\le p_i\le1\) with \(h=\sum_i p_i>3\), put
\(x=\sum_i p_i s_i\). If
\[
 \sum_{j=0}^n(s_j-s_{j+1})(a-R_{[j]})\le Y,
\]
then every triple admissible for \(a,h,x\) satisfies
\begin{equation}\label{eq:weighted-quartic}
 B_0-\theta Y+\sum_i p_i F(s_i)\le0,\qquad
 F(t)=t^2(A-Bt+Ct^2),\qquad\theta>0 .
\end{equation}
\end{lemma}

Section~\ref{sec:moment-derivation} derives this lemma from Lemma M1
of the supplement. For our application, take the weights from
Section~\ref{sec:concentration}. The intervals \([i-1,i]\cap[0,h]\)
have total length \(h\), so \(\sum_i p_i=h\),
\(0\le x\le h\bar s\) and \(0\le v\le(h-10)\bar s\), where
\(v=\sum_{i>10}p_i s_i\). We have \(h>12\) by Table~\ref{tab:parameters}
and \(0.070<\bar s<0.0815\) by Lemma~\ref{lem:input-density}.
Lemma~\ref{lem:input-pair} gives
\(-\widehat f(\{i,j\})<687/20000<0.042<3\bar s/5\).
Thus all the hypotheses on the coefficients and weights hold.

\subsection{Lower bounds from tangents}

The comparison line gives \(Y\) in terms of weighted sums of the
\(s_i\). An affine minorant of \(F\) gives a lower bound for the quartic sum
in terms of the same quantities. Suppose the tangent at
\(u\) lies below \(F\) on \([0,\bar s]\). Multiplying the tangent
inequality at each \(s_i\) by \(p_i\) and summing gives
\[
 \sum_i p_i F(s_i)\ge
 \sum_i p_i\bigl(F(u)+(s_i-u)F'(u)\bigr)
 = h F(u)+(x-hu)F'(u).
\]
In rows 6--12, \(Y=ax/h\), so the lower bound for the left side of
\eqref{eq:weighted-quartic} no longer involves the individual \(s_i\).

In rows 1--5, \(Y=\sigma(x-v)+\beta v\) also depends on
\(v=\sum_{i>10}p_i s_i\). To retain the distinction between the
two slopes, we use a separate tangent for each group of indices.
Since \(p_i=1\) for \(i\le10\), the two groups have total weights
\(10\) and \(h-10\), with weighted sums \(x-v\) and \(v\), respectively.
For fixed \(a,h,x\) and fixed tangents the bound is affine in \(v\),
so we need only check the two endpoints of \([0,(h-10)\bar s]\).

\begin{lemma}\label{lem:tangent}
For each row of Table~\ref{tab:parameters}, every \(a\in[\ell,b]\)
and every \(0\le x\le h\bar s\), there is a triple admissible for
\(a,h,x\) with the following properties.
\begin{itemize}
\item In rows 6--12, a tangent at \(u\) lies below \(F\) on \([0,\bar s]\) and
\[
 B_0-\theta ax/h+hF(u)+(x-hu)F'(u)>0 .
\]
\item In rows 1--5, two tangents \(\mu_k t+\nu_k\), \(k=1,2\), lie below
\(F(t)\) on \([0,\bar s]\). At both \(v=0\) and \(v=(h-10)\bar s\),
\[
 B_0+10\nu_1+(h-10)\nu_2+
 (\mu_1-\theta\sigma)(x-v)+(\mu_2-\theta\beta)v>0 .
\]
\end{itemize}
\end{lemma}

The proof of Lemma~\ref{lem:tangent} begins in
Section~\ref{sec:tangent-test}. The substitution \(y=x/(h\bar s)\)
gives the same range \(0\le y\le1\) in every row. On each closed
rectangle in the \((a,y)\)-plane, we verify both admissibility and
the tangent bounds. The calculation for rows 1--5 uses \(564\)
rectangles and covers row 5 up to \(a=0.202\), beyond the required
endpoint \(a=0.200\). For rows 6--12 we use \(182\) rectangles.

\begin{proof}[Proof of Lemma~\ref{lem:moment-bound}]
Suppose \eqref{eq:two-rate} holds. Choose the triple given by
Lemma~\ref{lem:tangent} and apply Lemma~\ref{lem:weighted-moment}
with this \(Y\). In rows 6--12 the single tangent gives a strictly
positive lower bound for the left side of \eqref{eq:weighted-quartic}.
In rows 1--5 use the first tangent for \(i\le10\) and the second
for \(i>10\). The resulting affine function of \(v\) is positive at
both endpoints of \([0,(h-10)\bar s]\) by Lemma~\ref{lem:tangent}
and hence throughout the interval. Both cases contradict
\eqref{eq:weighted-quartic}.
\end{proof}

\subsection{Admissible parameters and the quartic}\label{sec:parameters}

We now specify the admissible triples \((B_0,\theta,F)\) in
\eqref{eq:weighted-quartic}. Recall that \(a=2^{-n}|\F|\),
\(s_i=\widehat f(\{i\})\), \(h=\sum_i p_i>3\) and
\(x=\sum_i p_i s_i\), where \(0\le p_i\le1\).
The labels (M3a)--(M9) refer to the proof of Lemma M1 in
\texttt{WeightedMoment.md}. That proof uses \(t_1=\vartheta\),
\(X=x\) and \(s=\bar s=a-1/8\). We retain the subscript \(s\)
in \(r_s,T_s,Z_s,\chi_s\).

In this appendix \(M\) denotes a multiplier in (M9). The common
weight \(M=\max_i s_i\) from Section~\ref{sec:cubic} is no longer used.
Write \(W=a(1-a)\)
for the sum of squares of the nonconstant Fourier coefficients.
In the estimate on neighbours in (M6), singletons have weight
\(\vartheta\), and nonempty indices \(S\) with \(A_S<0\) have weights
\(\beta_e,\beta_o\) according to parity. These weights are independent
of the slope \(\beta\). The choice \(\ell_0=1\) uses an additional
bound for odd sets of size at least five, derived in
Section~\ref{sec:moment-derivation}. For (M6) we require
\[
\begin{gathered}
 \epsilon=0.015,\quad \lambda\in\{0.25,0.31,0.40\},\quad \vartheta\in\{0.90,0.94,1\},
 \quad r_s=12(1-\vartheta),\\
 \beta_e=1+\lambda+\epsilon,\quad\beta_o=1+\lambda-\epsilon,\quad
 \kappa_-=\min(26\beta_e^2/9,3\beta_o^2),\\
 d_0\ge\max\{11\beta_e^2/18-1/2+\bar s,\
    3(\beta_o^2-1)/4+(12\beta_o-9-3\beta_o^2-r_s(\beta_o-1))\bar s\},\\
 \zeta=\beta_e^2/4,\qquad T_s=1/4+(2-r_s-\vartheta^2)\bar s,\\
 (\ell_0,c_0)=(0,0)\quad\text{or}\quad
      (1,(1/3+(9-r_s)\bar s)/(h-3)).
\end{gathered}
\]
Take \(0\le z<1/2\), \(b_0,\pi,\pi_1\ge0\), \(q\ge t\ge0\),
\(g>0\), and \(3q^2\ge\kappa_-t^2\).
Here \(g\) is the parameter in the completed square in
Section~\ref{sec:neighbours}. In (M8) we bound fourth powers by expanding
\(A_S^2(A_S-q)^2\ge0\) for \(A_S>0\) and
\(A_S^2(|A_S|-t)^2\ge0\) for \(A_S<0\), always with \(S\ne\varnothing\). The parameter \(t\) here is distinct from
the argument of the polynomial in \eqref{eq:weighted-quartic}.

In (M4), \(z\) determines how much of the contribution from positive
coefficients we retain. The estimates differ for a pair of
opposite signs and a pair of negative coefficients. The former use \(\omega\)
(or \(\omega_1\) at a singleton) and \(b_0\), while the latter use \(\rho\).
For (M4) and the elimination in (M9), put
\[
\begin{aligned}
 \rho_0&=\max\{\epsilon,2z-\lambda(1-2z)\},&
 \rho&=\rho_0+(1-2z)^2\epsilon^2/(16\rho_0),\\
 z_1&=z+(1-\vartheta)(1-2z)/2,& \Omega(v,r)&=(v-3b_0r^2/2)^2+2b_0r^3,\\
 \omega&=\Omega(z,\pi),& \omega_1&=\Omega(z_1,\pi_1),\\
 w&=2g/(1-2z),& M&=1-g^2(3q^2-\kappa_-t^2)+g^2\bar s d_0,\\
 \theta&=\bigl(M-g^2\bar s(d_0+\zeta)\bigr)/2,\\
 Z_s&=w(\omega_1-\omega)-g^2\bar s(1-\vartheta^2),&\chi_s&=Z_s-g^2\bar s(1-\vartheta^2) .
\end{aligned}
\]
To obtain (M9) we impose four sign conditions.
In order, they allow us to use the bound \(Y\), discard a sum over
opposite signs, pass from all singleton cubes to the weighted sum,
and discard a multiple of the sum of \(|A_T|^3\) over negative coefficients.
Write \([Z_s]_+=\max\{Z_s,0\}\).
\begin{equation}
 \begin{gathered}
\theta>0,\qquad w(b_0-\rho)\le g^2\bar s\beta_e^2,\qquad [Z_s]_+x\le g^2\bar s T_s,\\
M-wx(\omega+\rho)-g^2\bar s\{(1+\beta_e^2)x-2(3q+\kappa_-t)\}\ge0.
\end{gathered}\label{eq:moment-side}
\end{equation}
The preceding restrictions and \eqref{eq:moment-side} define
the admissible parameters. Collecting like powers of the \(s_i\)
gives the following coefficients in \eqref{eq:weighted-quartic},
with \(-B\) the cubic coefficient.
\[
\begin{aligned}
 A&=wa^2+g^2\bar s^2/2+(2-r_s)g^2\bar s^3+3\bar s g^2q^2-g^2\bar s^2(1/4-\bar s)\\
 &\quad+g^2\bar s^2\{d_0+\zeta+\ell_0(1/2+6\bar s)+2c_0\},\\
 B&=wa+(g^2\bar s+\chi_s)x+6\bar s g^2q+g^2\bar s(d_0+\zeta)+2\ell_0g^2\bar s^2,\\
 C&=w\omega+4\bar s g^2+\chi_s,\\
 B_0&=M(a^3-(\tfrac a2-a^2)\bar s)-w\omega xa^3
    -g^2\{\bar s^2W+\bar s^3a+\bar s xa^3-3\bar s(2qa^3-q^2W)\}\\
 &\quad+g^2\{\bar s^2(1/2+\bar s)(\tfrac a2-a^2)+\bar s^2(1/4-\bar s)a/2-\bar s(2d_0+2\zeta)a\bar s/4\}\\
 &\quad+g^2\bar s^2\{-3\ell_0\bar s a+c_0(x/4-3a/2)\}+g^2r_s \bar s^3a/2 .
\end{aligned}
\]

\subsection{Derivation of the weighted moment inequality}\label{sec:moment-derivation}
Lemma M1 of \texttt{WeightedMoment.md} gives Lemma~\ref{lem:weighted-moment}
with the parameters of Section~\ref{sec:parameters}. We explain the change
of weights in (M4) and the signs needed to pass from (M8) to (M9).

\step{Using both orientations of a pair}
In Section~\ref{sec:neighbours} we kept only terms with \(A_T<0\) in \eqref{eq:negative}.
For nonempty \(S=T\triangle\{i\}\) and \(T\) with \(A_S=c>0\) and \(A_T=-r<0\),
the two orientations contribute \(rc^2\) and \(-cr^2\), apart from \(p_i s_i\).
In (M4) we use \(cr^2\) from the reverse orientation to compensate
for replacing \(rc^2\) by \((1-2z)\beta_S rc^2\), up to two cubic errors.

In detail, set \(\beta_S=\vartheta\) for singletons and \(\beta_S=1\)
for the other nonnegative coefficients. For nonempty \(S\) with
\(A_S<0\), use \(\beta_e\) or \(\beta_o\) according to the parity of \(|S|\).
At each \(T\ne\varnothing\) with \(A_T<0\), replace \(D_T\) by
\[
 D'_T=\sum_i p_i s_i\,\beta_{T\triangle\{i\}} A_{T\triangle\{i\}}^2.
\]
For the pair above take \((\tau,\pi')=(z_1,\pi_1)\) if \(S\) is a singleton
and \((z,\pi)\) otherwise. The estimate in the proof of (M4) is
\[
 cr^2\ge 2\tau c^2r-\Omega(\tau,\pi')c^3-b_0r^3,\qquad
 2\tau=1-(1-2z)\beta_S .
\]
Thus \(2\tau c^2r=rc^2-(1-2z)\beta_S rc^2\).
We sum the cubic errors separately. Multiplying (M4) by \(w=2g/(1-2z)\) absorbs the
common factor \(1-2z\), leaving \(\beta_S\) as the weight of \(c^2\) in \(D'_T\).
In particular, this weight is one whenever \(|S|>1\) and \(A_S>0\).

\step{Combining the estimates}
As in (M3a), let \(\sum_+\) and \(\sum_-\) refer to nonempty indices
with \(A_S>0\) and \(A_S<0\), respectively. Put
\[
 U=\sum_-m_S A_S^2,\qquad V=\sum_-|A_S|^3,\qquad
 D=\sum_+(\bar s-A_S)A_S^2+\sum_-(\bar s-m_S)A_S^2 .
\]
These three symbols are local to this argument. Here \(U\) is the part of
\eqref{eq:by-prefix} from negative coefficients and \(V\) is the sum of their
cubed absolute values. The loss \(D\) comes from replacing \(\bar s\) by \(A_S\)
for positive coefficients and by \(m_S\) for negative ones.
Indeed, \(\bar s W-D=\sum_+A_S^3+U=a^3+V+U\) by \eqref{eq:cubic}.
Since \(A_S\le m_S\) for \(S\ne\varnothing\), this is at most
\(\sum_{S\ne\varnothing}m_S A_S^2\). Thus \eqref{eq:by-prefix} and the
assumed bound \(Y\) give
\[
 a^3-\bar s W+D+U+V=0,\qquad D\ge(a\bar s-Y)/2.
\]
For \(T\ne\varnothing\) with \(A_T<0\), Lemma~\ref{lem:single} gives \(m_T\ge |A_T|>0\).
Completing the square as in Section~\ref{sec:neighbours} gives
\[
 U\ge 2g\sum_- |A_T|D'_T-g^2\sum_-\frac{(D'_T)^2}{m_T}.
\]
Multiplying (M4) by \(w=2g/(1-2z)\) bounds the first term from below.
Since the second sum has coefficient \(-g^2\), we need an upper bound for it.
By counting common neighbours, (M6) gives such a bound in which a weighted
sum of fourth powers is subtracted. Substituting the lower bound from (M8)
for this sum of fourth powers preserves the upper bound and hence the lower
bound for \(U\). The coefficient of \(U\) on the right is now \(1-M\).
Moving this term to the left leaves \(MU\). Adding
\(M(a^3-\bar s W+D+V)\) to both sides makes the left side zero.

\step{How the four conditions in \eqref{eq:moment-side} enter}
The coefficient of \(D\) is \(M-g^2\bar s(d_0+\zeta)=2\theta>0\).
The bound on \(D\) therefore introduces \(Y\) through
\(2\theta D\ge\theta a\bar s-\theta Y\).

For adjacent coefficients of opposite signs, let \(N_\times\) be the weighted
sum of \(|A_T|^3\) over the negative endpoints \(T\),
\[
 N_\times=\sum_i p_i s_i
 \sum_{\substack{T\ne\varnothing,\ A_T<0\\ A_{T\triangle\{i\}}>0}}|A_T|^3 .
\]
In (M4) these pairs cost \(b_0N_\times\), leaving at most
\(\rho(xV-N_\times)\) for pairs with both ends negative.
In (M6a) the common neighbour of two coinciding ends must be negative.
Thus we first exclude the pairs counted by \(N_\times\), then use
\(\beta_S^2\le\beta_e^2\) for the remaining negative ends \(S\).
Their contribution is at most \(\bar s\beta_e^2(xV-N_\times)\).
The net coefficient of \(N_\times\) is therefore
\(g^2\bar s\beta_e^2-w(b_0-\rho)\), nonnegative by the second condition.

For singletons write \(P=\sum_i p_i s_i^2\), \(Q_3=\sum_i p_i s_i^3\)
and use a star for the corresponding sums with all weights one.
Replacing \(Q_{3*}\) by \(Q_3\) could lose a term when \(Z_s>0\).
We must first retain the correction for \(P_*-P\) in (M6).
Since \(0\le Q_{3*}-Q_3\le\bar s(P_*-P)\), the third condition, (M8a), gives
\[
 g^2\bar s^2 T_s(P_*-P)-Z_s x(Q_{3*}-Q_3)
 \ge\bar s\bigl(g^2\bar s T_s-[Z_s]_+x\bigr)(P_*-P)\ge0 .
\]
The coefficient of \(P^2\) is \(-g^2\bar s\vartheta^2\), so using
\(P^2\le xQ_3\) by Cauchy--Schwarz again gives a lower bound.

Finally, adding the cubic identity with multiplier \(M\) contributes
\(MV\). Estimates (M4) and (M6) subtract multiples of \(V\), while (M8)
returns \(2g^2\bar s(3q+\kappa_-t)V\). The net coefficient is
\[
 M-wx(\omega+\rho)-g^2\bar s(1+\beta_e^2)x+2g^2\bar s(3q+\kappa_-t).
\]
By the fourth condition this is nonnegative, so we can drop its product
with \(V\ge0\). Collecting the remaining terms gives
\(0\ge B_0-\theta Y+AP-BQ_3+C\sum_i p_i s_i^4\), as in
\eqref{eq:weighted-quartic}.
\step{The denominator in \(c_0\)}
When \(\ell_0=1\), (M6) needs a lower bound on the sum \(H_5\) of
\(A_S^2\) over odd \(S\) of size at least five. Weight the singleton identities
in the proof of \eqref{eq:odd-first-moment} by \(p_i\) and sum. This expresses
\(x/4\) as a sum of \(A_S^2\) over odd \(S\) with weights \(\sum_{i\in S}p_i\).
The singletons contribute \(P\le P_*\).
By \eqref{eq:parity-identities} the triples have unweighted sum
\(a/2-P_*-H_5\), so their weighted contribution is at most \(3(a/2-P-H_5)\). Each larger odd index has weight at most \(h\). Comparing the two weights explains the denominator \(h-3\) in \(c_0\), since
\[
 \frac{x}{4}\le P+3(a/2-P-H_5)+hH_5,\qquad
 (h-3)H_5\ge x/4-3a/2+2P.
\]

\subsection{The tangent test}\label{sec:tangent-test}
To prove Lemma~\ref{lem:tangent}, we test each chosen tangent
directly, without assuming that \(F(t)=At^2-Bt^3+Ct^4\) is convex.
For a proposed point of tangency \(u\ge0\) and any argument
\(\xi\in[0,\bar s]\), the remainder factors as
\[
 F(\xi)-F(u)-(\xi-u)F'(u)
  =(\xi-u)^2\{A-B(\xi+2u)+C(\xi^2+2\xi u+3u^2)\}.
\]

Substituting the definition of \(\chi_s\) gives
\(C=w\omega_1+2g^2\bar s(1+\vartheta^2)>0\), since \(\omega_1\ge0\).
Thus the derivative of the expression in braces satisfies
\(-B+2C(\xi+u)\le -B+2C(\bar s+u)\). If this upper bound is negative,
the expression is smallest at \(\xi=\bar s\), so positivity there
proves the tangent inequality throughout the interval.
In rows 6--12 we also need the lower bound after summation to be
positive. The tangent has intercept
\(F(u)-uF'(u)=u^2(-A+2Bu-3Cu^2)\), so for \(Y=ax/h\) the three
tests are
\begin{equation}
\begin{aligned}
 B-2C(\bar s+u)&>0,\\
 A-B(\bar s+2u)+C(\bar s^2+2\bar s u+3u^2)&>0,\\
 \Psi:=B_0+hu^2(-A+2Bu-3Cu^2)+x(F'(u)-\theta a/h)&>0 .
\end{aligned}\label{eq:moment-tangent}
\end{equation}

Indeed, put \(\xi=s_i\) in the tangent inequality and sum with
weights \(p_i\). Since \(\sum_i p_i=h\), \(\sum_i p_i s_i=x\)
and \(Y=ax/h\) in rows 6--12, the third inequality gives
\[
 B_0-\theta ax/h+\sum_i p_i F(s_i)
 \ge B_0-\theta ax/h+hF(u)+(x-hu)F'(u)=\Psi>0,
\]
contrary to \eqref{eq:weighted-quartic}.

\subsection{Two slopes in rows 1--5}
We again write \(v=\sum_{i>10}p_i s_i\), as in
Section~\ref{sec:concentration}. In rows 1--5 the proposed
upper bound in \eqref{eq:two-rate} is \(Y=\sigma(x-v)+\beta v\).
Suppose this bound holds. Since \(p_i=1\) for \(i\le10\),
\eqref{eq:weighted-quartic} gives
\[
 B_0+\sum_{i\le10}\bigl(F(s_i)-\theta\sigma s_i\bigr)
       +\sum_{i>10}p_i\bigl(F(s_i)-\theta\beta s_i\bigr)\le0 .
\]

\step{Choosing two tangents}
For fixed \(a,x\), choose a tangent \(\mu_k t+\nu_k\) for each
group \(k=1,2\), independently of \(v\). The first two tests
in \eqref{eq:moment-tangent} ensure that
\(F(t)\ge\mu_k t+\nu_k\) on \([0,\bar s]\) for each tangent.
Thus the left side of the preceding inequality is at least
\[
 B_0+10\nu_1+(h-10)\nu_2+
    (\mu_1-\theta\sigma)(x-v)+(\mu_2-\theta\beta)v .
\]
With a common tangent the coefficient of \(v\) would be
\(\theta(\sigma-\beta)>0\). Minimizing at \(v=0\) would then
eliminate the smaller slope \(\beta\) from the estimate.
With two tangents the coefficient becomes
\(\theta(\sigma-\beta)-(\mu_1-\mu_2)\). Choosing the slope difference
to offset \(\theta(\sigma-\beta)\) reduces the loss from minimizing over \(v\).
B80 checks strict positivity at \(v=0\) and \(v=(h-10)\bar s\),
even when the given \(x\) restricts \(v\) to a smaller interval.

\step{Checking a rectangle}
B80, Sections~5--6, fixes the free parameters and both points of
tangency on each rectangle in the \((a,y)\)-plane, where
\(y=x/(h\bar s)\). B80 checks admissibility throughout the
rectangle. For the tangent bounds it suffices to check the two
edges of constant \(y\). Indeed, for fixed \(a\), the coefficients
\(A,C,\theta\) are constant and \(B,B_0\) are affine in \(x\).
Thus the first two expressions in \eqref{eq:moment-tangent} are
affine in \(x\) for each tangent.
At either endpoint of the interval for \(v\), the only term quadratic
in \(x\) comes from \(x\mu_1\). If \(u\) is the first point of tangency,
the coefficient of \(x^2\) is
\(-3(g^2\bar s+\chi_s)u^2\). To determine its sign, note that
\[
 g^2\bar s+\chi_s=w(\omega_1-\omega)+g^2(2\vartheta^2-1)\bar s .
\]
Only \(\bar s=a-1/8\) varies on the right. The expression is affine in
\(a\), so the checks in \texttt{B80.py} that it is positive at both density
endpoints give \(g^2\bar s+\chi_s>0\) throughout the rectangle.
The quadratic coefficient is therefore nonpositive, and the lower
bound is concave in \(x\). Since \(x=h\bar s y\),
each expression attains its minimum at an endpoint of the interval
for \(y\) when \(a\) is fixed.

On each edge where \(y\) is constant, these expressions are
polynomials in \(a\) of degree at most five. On the density
interval \([l,H]\) of the rectangle, write such a polynomial
\(P\) in the Bernstein basis,
\[
 P(l+(H-l)\tau)=\sum_{i=0}^5 c_i\binom5i \tau^i(1-\tau)^{5-i}
 \ \ge\ \min_{0\le i\le5}c_i\qquad(0\le\tau\le1).
\]
The basis functions are nonnegative and sum to one. Thus if all
six coefficients are strictly positive, so is \(P\) on the entire edge.

\step{Coverage}
The first five moment tests in \texttt{B80.py} use
\(67,100,128,73,196\) closed rectangles for rows 1--5 of
Table~\ref{tab:parameters}, respectively. The fifth test extends
to \(0.202\), but we use it only up to \(0.200\). The next subsection
covers densities from \(0.200\) onwards using one slope, so we
do not need the sixth test in B80. At each shared endpoint
either adjacent row gives a strict inequality.

\subsection{One slope in rows 6--12}
Here \(\sigma=\beta=a/h\), so using the same tangent for both groups
gives the bound \(\Psi\) in \eqref{eq:moment-tangent}.
On each rectangle we check admissibility, \(C>0\) for the tangent
test and \(g^2\bar s+\chi_s>0\) for concavity of \(\Psi\) in \(x\).

\step{Closed rectangles}
As before, \(y=x/(h\bar s)\) ranges over \([0,1]\) for every
density \(a\). On each closed rectangle we take
\[
 (a,y)\in[l,H]\times[L,R],\qquad
 \lambda,\vartheta,q,t,g,z,u,\pi,\pi_1,\ell_0\quad\text{constant}.
\]
The data record \(1-\vartheta\) in place of \(\vartheta\).
Across the 182 rectangles, \texttt{receipt\_v1.py} verifies
\(\min(q-t)=1793/100000>0\). We fix the two remaining constants
at opposite ends of the density interval, choosing \(d_0\) at \(H\)
and \(b_0\) at \(l\). We evaluate all other expressions at
\(\bar s=a-1/8\) and \(x=h\bar s y\).

\step{Side conditions}
Both lower bounds on \(d_0\) increase with \(a\), so we take
their maximum at \(H\). For the first two conditions in
\eqref{eq:moment-side} we use
\[
 2\theta=1-g^2(3q^2-\kappa_-t^2)-g^2\bar s\zeta,\qquad
 b_0=\rho+g^2(l-\tfrac18)\beta_e^2/w.
\]
Thus \(\theta\) is smallest at \(H\). The right side of the second
condition increases with \(a\), and equality holds at \(l\).
For the third condition, \(Z_s\) is nonincreasing in \(a\) and
\[
 x\le hR(H-\tfrac18),\qquad
 \frac{d}{d\bar s}(\bar sT_s)=1/4+2(2-r_s-\vartheta^2)\bar s>0,
\]
since the derivative is affine and positive at both endpoints
of \([0,0.0815]\). We may thus evaluate \([Z_s]_+\) and
\(\bar s T_s\) at \(a=l\) and use the displayed upper bound for
\(x\). The left side of the last inequality in
\eqref{eq:moment-side} decreases with \(x\). At \(y=R\) it is a
concave quadratic in \(a\), so we need only check \(a=l,H\).
The same endpoints suffice for \(C\) and \(g^2\bar s+\chi_s\),
which are affine in \(a\).

\step{Reduction to two edges}
For fixed \(a\), the first two expressions in
\eqref{eq:moment-tangent} are affine in \(x\). The last is
concave in \(x\), with quadratic coefficient
\(-3(g^2\bar s+\chi_s)u^2\). Hence all three attain their minima
at \(y=L\) or \(y=R\).

\step{Bernstein coefficients}
On each edge, every expression is a polynomial \(P\) in \(a\)
of degree at most five. Its values at \(l+(H-l)i/5\),
\(0\le i\le5\), determine \(P\). We use these values to compute the six
Bernstein coefficients and verify that each is
strictly positive. For example, the first record of
\texttt{independent.py} has \(h=12.80\) and covers
\([0.200,0.201]\times[0,1/4]\). At \(y=1/4\) all six coefficients
of \(\Psi\) exceed \(0.00064\).

\step{Coverage}
For each row we start with \([\ell,b]\times[0,1]\).
If a rectangle fails a test, we bisect it in \(y\) and, when
\(30(H-l)\ge R-L\), also in \(a\). Each new rectangle includes
its boundary. Every final rectangle passes all tests, and the
maximum depth of subdivision is seven. The counts by row are
\[
 \begin{array}{c|rrrrrrr|r}
 \text{Table~\ref{tab:parameters} row}&6&7&8&9&10&11&12&\text{total}\\ \hline
 \text{rectangles}&33&33&31&28&23&23&11&182 .
 \end{array}
\]
To check coverage independently, we project the rectangles onto the \(a\)-axis
and subdivide each density interval at all endpoints of these
projections. Figure~\ref{fig:slabs} illustrates the resulting vertical
slabs. Every rectangle meeting the interior of a slab spans its full
width, since no vertical edge falls inside the slab. For each closed
slab, we sort the vertical intervals \([L_i,R_i]\) of the rectangles
spanning it by lower endpoint. For the \(m\) intervals in this order we verify
\[
 L_1=0,\qquad R_i=L_{i+1}\ (1\le i<m),\qquad R_m=1.
\]
Thus the strict inequalities hold on the entire region, including
all boundaries. This proves Lemma~\ref{lem:tangent}.

\begingroup
\floatplacement{figure}{H}
\begin{figure}
\centering
\tikzset{every picture/.append style={x=1cm,y=.227cm,font=\small,>=Stealth}}
\begin{tikzpicture}
 \fill[deep!8] (0,0) rectangle (4.6,14);
 \draw[deep,thick] (0,0) rectangle (9.2,14);
 \foreach \i in {2,...,12} {\draw[deep!82,thin] (0,\i)--(9.2,\i);}
 \draw[accent,thick] (4.6,2)--(4.6,12);
 \foreach \v/\lab in {0/98,2/100,7/105,12/110,14/112}{
  \draw[axis](-.08,\v)--(0,\v);
  \node[left] at(-.10,\v){\(\lab/128\)};
 }
 \foreach \v/\lab in {0/0.200,4.6/0.2005,9.2/0.201}
    \node[below=2pt] at(\v,0){\(\lab\)};
 \node[right] at(9.65,-1.18){\(a\)};
 \node[left] at(-.1,16){\(y\)};
\end{tikzpicture}
\caption{Part of row 6, enlarged vertically. For \(y\) between
\(100/128\) and \(110/128\), the rectangles split at \(a=0.2005\).
The rectangles immediately above and below this range span both slabs.}
\label{fig:slabs}
\end{figure}
\endgroup

\end{document}